\documentclass[12pt,letterpaper]{article}
\usepackage{mathrsfs,amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\allowdisplaybreaks[2]
\usepackage{enumitem}
\usepackage[backend=biber,style=alphabetic,sorting=nyt,maxnames=99,giveninits=true,doi=true,url=false,isbn=false,eprint=true]{biblatex}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\newcommand{\R}{\mathbb R}\newcommand{\E}{\mathbb E}\newcommand{\Pp}{\mathbb P}\newcommand{\Qq}{\mathbb Q}
\newcommand{\dd}{\,\mathrm d}\newcommand{\cE}{\mathcal E}\newcommand{\cL}{\mathcal L}\newcommand{\cA}{\mathcal A}\newcommand{\cF}{\mathcal F}
\newcommand{\Div}{\operatorname{div}}\newcommand{\Ran}{\operatorname{Ran}}\newcommand{\sech}{\operatorname{sech}}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}\newcommand{\tr}{\operatorname{tr}}\newcommand{\Wcal}{\mathcal W}
\newtheorem{theorem}{Theorem}[section]\newtheorem{lemma}[theorem]{Lemma}\newtheorem{proposition}[theorem]{Proposition}\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}\newtheorem{assumption}[theorem]{Assumption}

\numberwithin{equation}{section}
\title{Classical regularity and attainment in portfolio choice with nonhomothetic utility}
\author{Yuanhong Wei\textsuperscript{1}\thanks{Email: \href{mailto:202410074@stu.neuq.edu.cn}{\nolinkurl{202410074@stu.neuq.edu.cn}}. ORCID: \href{https://orcid.org/0009-0009-8029-5964}{0009-0009-8029-5964}.}\quad and\quad Zhenyu Sun}
\affil{\textsuperscript{1}School of Mathematics and Statistics, Northeastern University at Qinhuangdao, Qinhuangdao, Hebei Province, China}
\date{December 7, 2026}
\hypersetup{pdftitle={Classical regularity and attainment in portfolio choice with nonhomothetic utility},pdfauthor={Yuanhong Wei and Zhenyu Sun},pdfsubject={Unspanned factors, state-dependent utility, degenerate HJB equations, and square-integrable portfolios}}
\begin{document}
\maketitle
\begin{abstract}
We study terminal-utility maximization when traded exposure must be square-integrable under the physical measure. For the stochastic-factor results, we assume smooth market coefficients and relative risk aversion bounded above and away from zero. For smooth state-dependent preferences, a market price of risk uniformly separated from the factor-hedging span gives a classical value function and a strong optimal portfolio on every finite horizon. The proof bounds the wealth and factor derivatives of log marginal utility jointly. For state-independent $C^4$ utility and one factor orthogonal to a single traded risk, a uniform finite-order condition allows the risk price to vanish and change sign. Subelliptic estimates for the marginal equation and parabolic regularity in the factor variable give a classical value even at these zeros. In both markets the optimal dual coefficient has a deterministic bound uniform over initial states and multipliers. With deterministic investment opportunities we can dispense with the risk-aversion bounds. Under static budget and integrability conditions, the value is attained precisely when the static optimal payoff belongs to $L^2$ under the physical measure. An explicit utility family has a critical horizon at which attainment depends on initial wealth, although the value remains smooth.
\end{abstract}
{\raggedright\small\noindent\textbf{Keywords.} Nonhomothetic utility; stochastic factors; classical regularity; degenerate Hamilton--Jacobi--Bellman equations; convex duality; square-integrable strategies.\par}
\tableofcontents

\section{Introduction}
In Merton's continuous-time portfolio model, risky-asset demand has a myopic component driven by current risk premia and a hedging component driven by changes in future investment opportunities \cite{Merton71,Merton73}. Constant relative risk aversion often allows wealth to be scaled out of the problem. When relative risk aversion varies with wealth, the optimal exposure depends on how marginal wealth value changes with both wealth and the factor state. Terminal utility may also depend on the economic state. For example,
\[
U(x,y)=U_0(xe^{-g(y)})
\]
values terminal wealth in units of a factor-dependent price index. Brennan and Xia study this source of risk in dynamic asset allocation \cite{BX02}. Londo\~no gives a martingale formulation of state-dependent preferences \cite{Lon09}. Our factor is observable and exogenous, and the objective is ordinary expected terminal utility.

Zariphopoulou \cite[Section~3, Problem~3]{Zar09} asks for conditions under which a stochastic-factor portfolio problem admits a regular value function and a verification theorem. We require wealth to stay nonnegative and traded exposure to be square-integrable in expectation. These constraints bring two questions into view. Can the factor noise preserve regularity at a state where the market price of risk vanishes? If the value is smooth, must the maximizing payoff be attainable by a strategy in the prescribed class? We give sufficient conditions for the first conclusion and an exact answer to the second for deterministic investment opportunities.

Let $A_V=-xV_{xx}/V_x$ denote indirect relative risk aversion, and let $s=\nabla_y\log V_x$ denote the factor sensitivity of marginal wealth value. In exposure coordinates, the optimal proportional position decomposes as
\begin{equation}\label{eq:introhedge}
\frac{\vartheta^*}{x}=\frac{\lambda}{A_V}+\frac{C^\top s}{A_V}.
\end{equation}
The matrix $C$ records instantaneous covariances between factor innovations and traded risks. The hedging term lies in $\Ran C^\top$. A component of $\lambda$ perpendicular to this space survives any choice of hedging demand. If its norm has a positive uniform lower bound, the optimal exposure stays separated from zero in proportion to wealth. We prove that this primitive condition preserves parabolicity of the marginal equation and gives a classical solution on every finite horizon for several assets, several factors, and state-dependent utility. Correlated single-asset markets are treated by a separate scalar coefficient condition.

In an orthogonal single-factor market, we also consider smooth risk prices satisfying
\[
\inf_y\sum_{j=0}^m|\lambda^{(j)}(y)|^2>0.
\]
This condition permits $\lambda$ to change sign and have zeros of any prescribed finite order. We approximate the market by nondegenerate markets and use a uniform Harnack estimate for the rescaled vector fields to obtain compactness of the marginal gradients. An ordinary parabolic equation in the factor variable then recovers the classical derivatives of the value function. For the resulting continuous feedback, verification and strict concavity imply pathwise uniqueness, followed by strong existence on the original Brownian probability space.

In the nondegenerate and finite-order stochastic-factor markets above, optimal wealth is strictly positive, proportional exposure is bounded, and the dual density generated by marginal utility has a bounded orthogonal Brownian coefficient. A bound determined by the data and horizon applies simultaneously to all initial wealth levels, factor states, and dual multipliers. For deterministic opportunities, once the static budget and integrability conditions hold, attainment is equivalent to the static optimal payoff belonging to $L^2(\Pp)$. We construct a nonhomothetic utility family for which attainment depends on the horizon and wealth within a region of finite smooth values.

Two examples illustrate how wealth enters the hedging and dual controls. For purchasing-power preferences, the hedging component at remaining time $\tau$ has the expansion
\[
\left(1-\frac{1}{A_{U_0}(xe^{-g(y)})}\right)C^\top\nabla g(y)+O(\tau)\qquad(\tau\downarrow0).
\]
A utility mixture whose relative risk aversion crosses one can give this component opposite directions at low and high wealth. Suppose the positive risk price is bounded away from zero and varies with an orthogonal factor. If the conjugate utility is a finite positive mixture of at least two distinct negative powers, restricting the dual coefficient to the factor filtration strictly increases the dual value.

\subsection{Relation to existing research}
Kramkov and Schachermayer developed convex duality for utility maximization in general semimartingale markets \cite{KSch99,KSch03}. Under their assumptions, including two-sided bounds on relative risk aversion and $\sigma$-boundedness of prices in units of the optimal wealth process, Kramkov and S\^irbu \cite[Theorem~1]{KS06} prove twice differentiability of the primal and dual values in their initial arguments. They also prove that indirect risk aversion inherits the utility bounds and that the optimal terminal variables are differentiable in probability. Here we also obtain classical derivatives in the factor directions and bound the orthogonal coefficient of the optimal density in terms of the Markov coefficients and terminal preferences.

Nadtochiy and Zariphopoulou \cite{NZ13} study the marginal HJB equation by a splitting scheme. In their complete author version, Theorem~6.1 gives local uniform convergence to the viscosity solution, including at zero regularization. Theorem~6.2 gives a classical marginal solution for positive regularization. When the power exponent $\gamma$ in their Assumption~2 differs from one, Theorems~6.3 and~6.6 also give a classical regularized value equation and performance bounds for the approximate portfolios. Their condition~(2.5) bounds $x^\gamma U'(x)$ above and away from zero for a single $\gamma$ on the whole positive wealth axis. Our power mixtures can have different exponents at zero and infinity. Our classical results impose additional smoothness and geometric conditions on market coefficients.

Bian, Miao, and Zheng \cite[Theorem~3.8]{BMZ11} construct a classical HJB solution for nonsmooth utility with deterministic time-dependent coefficients and cone constraints. Their Theorem~4.1 identifies this solution with the value when the feedback generates a unique nonnegative strong wealth process and satisfies an exponential moment condition. Their Theorem~5.5 obtains the same identification from continuity of the value on the closed domain. For positive wealth, Horst et al.\ \cite[Theorems~4.1--4.2]{HHIRZ14} characterize an existing optimum by a forward--backward system and verify optimality of an adapted solution under integrability conditions. Mania and Tevzadze \cite[Theorems~3.1--3.2]{MT10} derive a backward stochastic partial differential equation and a verification result under semimartingale regularity assumptions on the value field. We obtain the joint classical value for specified stochastic-factor markets with traded exposure square-integrable in expectation.

The analytic tools are Lunardi's local theorem for fully nonlinear evolution equations and Schauder estimates \cite{Lun95}, together with the scalar divergence-form interior regularity of Aronson and Serrin \cite{AS67,Aronson16}. The finite-order degenerate case uses the parameter-uniform metric-measure estimates and Harnack inequality of Capogna, Citti, and Rea \cite{CCR13}. Intrinsic Schauder theory for nondivergence operators of H\"ormander type is developed by Bramanti and Brandolini \cite{BB07}. At the degenerate set, we obtain ordinary classical derivatives from first derivatives of the marginal function and the factor equation for the value. The passage from weak to strong existence uses the Yamada--Watanabe theorem \cite{YW71}. 

Section~\ref{sec:market} states the model and main theorems. Sections~\ref{sec:estimates}--\ref{sec:classical} establish the uniform estimates and nondegenerate classical construction. Section~\ref{sec:finance} proves verification, convex duality, and approximation of utility, and Section~\ref{sec:finite} treats finite-order degeneracy. Section~\ref{sec:economics} studies dual information and purchasing-power hedges. Section~\ref{sec:attainment} gives the classification of square-integrable attainment. The appendices contain preference examples, relative-curvature estimates, deterministic-factor regularity, and extensions in time and factor coordinates.

\section{The market, preferences, and main results}\label{sec:market}
\subsection{Securities and the admissible class}
Let $W$ and $B$ be independent standard Brownian motions of dimensions $n$ and $d$, respectively, on their augmented natural filtration. Fix a constant matrix
\begin{equation}\label{eq:cov}
C\in\R^{d\times n},\qquad c=\norm C_{\mathrm{op}}<1,\qquad
R=I_d-CC^\top,\qquad D=R^{1/2}.
\end{equation}
The factor and discounted wealth satisfy
\begin{align}\label{eq:model}
\dd Y_t&=\beta(Y_t)\dd t+C\dd W_t+D\dd B_t,\qquad Y_0=y,\notag\\
\dd X_t&=\vartheta_t^\top\{\lambda(Y_t)\dd t+\dd W_t\},\qquad X_0=x>0.
\end{align}
The total instantaneous factor covariance is $I_d$, and $R$ is the factor covariance left unspanned by traded risks. If securities have excess drift $\mu-r\mathbf1$ and nonsingular volatility matrix $\Sigma$, then
\[
\lambda=\Sigma^{-1}(\mu-r\mathbf1),\qquad \vartheta=\Sigma^\top\pi,
\]
where $\pi$ is the vector of discounted amounts held in risky assets. The integrability condition is therefore imposed on $\Sigma^\top\pi$.

\begin{definition}\label{def:admissible}
For given $(x,y,T)$, let $\cA_T(x,y)$ consist of all $\R^n$-valued processes $\vartheta$ that are predictable on the full filtration and satisfy
\begin{equation}\label{eq:admissible}
\E\int_0^T|\vartheta_t|^2\dd t<\infty,\qquad
X_t\ge0\quad(0\le t\le T)\quad\Pp\text{-a.s.}
\end{equation}
For terminal preferences $U(x,y)$ and remaining horizon $\tau$, define
\begin{equation}\label{eq:value}
V(x,y,\tau)=\sup_{\vartheta\in\cA_\tau(x,y)}\E_{x,y}U(X_\tau,Y_\tau).
\end{equation}
Utility at $x=0$ is defined by its right limit, which may equal $-\infty$.
\end{definition}
For the preference classes below, utility has an integrable positive part under every admissible strategy; its negative part may have infinite expectation. In this paper, nonhomothetic utility means that relative risk aversion depends on wealth. State dependence of utility is an additional, separate feature. In calendar time, $V(x,y,t;T)=V(x,y,T-t)$. Utility is applied to discounted wealth; at a fixed horizon, a nominal-wealth objective is obtained by replacing $U(x,y)$ with $U(e^{rT}x,y)$.

\subsection{Two classes of preferences}
For noninteger $j+\alpha$, the space $C_b^{j+\alpha}$ consists of functions with bounded derivatives through order $j$ and uniformly $\alpha$-H\"older derivatives of order $j$.
\begin{assumption}[Smooth state-dependent preferences]\label{ass:smooth}
Fix $0<\alpha<1$. The market coefficients $\beta,\lambda$ belong to the appropriate vector-valued spaces $C_b^{4+\alpha}$. Utility satisfies $U\in C^6((0,\infty)\times\R^d)$, $U_x>0$, and $U_{xx}<0$. Set
\[
h_0(\ell,y)=\log U_x(e^\ell,y).
\]
Assume $\nabla_{\ell,y}h_0\in C_b^{4+\alpha}$, $h_0(0,\cdot)$ is bounded, and $U(1,\cdot)\in C_b^{4+\alpha}$. There are constants $0<a_-\le a_+<\infty$ such that
\begin{equation}\label{eq:cone0}
-a_+\le\partial_\ell h_0\le-a_-<0.
\end{equation}
\end{assumption}
The function $h_0$ itself may grow linearly in $\ell$. Terminal relative risk aversion is
\[
A_U(x,y)=-\frac{xU_{xx}(x,y)}{U_x(x,y)},
\]
and condition~\eqref{eq:cone0} gives it positive lower and upper bounds uniformly over wealth and the factor state.

\begin{assumption}[State-independent $C^4$ preferences]\label{ass:weak}
Utility depends only on wealth and satisfies $U\in C^4(0,\infty)$, $U'>0$, $U''<0$, and
\begin{equation}\label{eq:weakutility}
0<a_-\le -\frac{xU''(x)}{U'(x)}\le a_+<\infty.
\end{equation}
\end{assumption}
Both preference classes satisfy the Inada limits. Assumption~\ref{ass:weak} imposes local smoothness on higher derivatives. Market coefficient conditions are stated separately when that assumption is used. We write $C_b^\infty$ for smooth functions whose derivatives of every order, including order zero, are bounded.

Let $\Pi$ be the orthogonal projection onto $\ker C$. The principal market separation condition is
\begin{equation}\label{eq:separation}
\delta=\inf_{y\in\R^d}|\Pi\lambda(y)|>0.
\end{equation}
Since $\Ran C^\top$ is the orthogonal complement of $\ker C$, this condition requires a uniformly positive distance between $\lambda$ and the factor-hedging span.

The following quantities depend only on primitive data. Denote spatial Jacobians by $J_\lambda$ and $J_\beta$, and set
\begin{gather}\label{eq:constants}
M=\norm\lambda_\infty,\quad L=\norm{J_\lambda}_{\infty,\mathrm{op}},\quad
B_1=\norm{J_\beta}_{\infty,\mathrm{op}},\quad S_0=\norm{\nabla_yh_0}_\infty,\notag\\
m_a=\max_{a\in[a_-,a_+]}|1-a^{-1}|,\quad
\Gamma=1+2L^2/a_-^2+2B_1+2cLm_a,\quad E_0=(MLm_a)^2,\\
K(T)^2=(a_+^2+S_0^2)e^{\Gamma T}
+\frac{E_0}{\Gamma}(e^{\Gamma T}-1).\label{eq:K}
\end{gather}
For state-independent preferences, $S_0=0$.

\subsection{Two classical solvability theorems}
Write $\widetilde U(z,y)=\sup_{x>0}\{U(x,y)-zx\}$. For a bounded predictable $\R^d$-valued process $\nu$, define
\begin{equation}\label{eq:density}
L_t^\nu=\cE\left(-\int_0^t\lambda(Y_u)^\top\dd W_u
-\int_0^t\nu_u^\top\dd B_u\right).
\end{equation}
Here $\cE$ denotes the stochastic exponential. For a deterministic $N<\infty$, set
\begin{align}\label{eq:dual}
v_N(z,y,T)&=\inf_{|\nu|\le N}\E_y\widetilde U(zL_T^\nu,Y_T),
&v&=\inf_{N<\infty}v_N,\notag\\
\mathcal D_N(x,y,T)&=\inf_{z>0}\{v_N(z,y,T)+zx\},
&\mathcal D&=\inf_{N<\infty}\mathcal D_N.
\end{align}
The bound on the coefficient is an essential bound with respect to $\dd t\otimes\dd\Pp$.

\begin{theorem}[Nondegenerate markets]\label{thm:regular}
Under Assumption~\ref{ass:smooth} and condition~\eqref{eq:separation}, the value function is, on every finite horizon, a classical solution of
\begin{equation}\label{eq:HJB}
V_\tau=\tfrac12\Delta_yV+\beta\cdot\nabla_yV
-\frac{|\lambda V_x+C^\top\nabla_yV_x|^2}{2V_{xx}},
\qquad V(x,y,0)=U(x,y),
\end{equation}
with $V_x>0$ and $V_{xx}<0$. Define
\begin{equation}\label{eq:psk}
h(\ell,y,\tau)=\log V_x(e^\ell,y,\tau),\quad
p=h_\ell,\quad s=\nabla_yh,\quad k=\lambda+C^\top s.
\end{equation}
Then $-a_+\le p\le-a_-$, $p^2+|s|^2\le K(T)^2$, and $|k|\ge\delta$. For some $\eta>0$,
\begin{equation}\label{eq:hightrace}
h-h_0\in C([0,T];bc^{4+\eta}),\qquad
h_\tau\in C([0,T];bc^{2+\eta}).
\end{equation}
The feedback
\[
\vartheta^*(x,y,\tau)
=-\frac{x\,k(\log x,y,\tau)}{p(\log x,y,\tau)}
\]
generates the unique optimal wealth process on the given Brownian probability space. This process is strictly positive, and its exposure satisfies~\eqref{eq:admissible}. The fixed-multiplier and outer dual problems are uniquely attained, with optimal coefficient
\begin{equation}\label{eq:nustar}
\nu_t^*=-D^\top s(\log X_t^*,Y_t,T-t),\qquad
|\nu_t^*|\le\norm D_{\mathrm{op}}K(T).
\end{equation}
If $N\ge\norm D_{\mathrm{op}}K(T)$, then $v_N=v$ for all multipliers and initial factor states, and $\mathcal D_N=\mathcal D=V$.

If preferences instead satisfy Assumption~\ref{ass:weak}, while $\beta,\lambda\in C_b^{4+\alpha}$ and~\eqref{eq:separation} are retained, classical regularity holds at positive remaining times and the terminal condition is attained locally uniformly. The gradient bounds, strong optimal portfolio, and dual conclusions continue to hold.
\end{theorem}
Classical regularity means continuity of $V_\tau$, the first state derivatives, and the full state Hessian on the positive-wealth, positive-remaining-time domain. The equation holds there pointwise. The spaces $bc^r$ are defined in Section~\ref{sec:classical}. Uniqueness of controls means equality $\dd t\otimes\dd\Pp$-almost everywhere, and uniqueness of wealth means indistinguishability. The high-order trace~\eqref{eq:hightrace} applies to smooth preferences; the state-independent $C^4$ case has positive-time regularity and the original terminal trace. Section~\ref{sec:scalar} gives alternative conditions for correlated single-factor markets.

\begin{theorem}[Finite-order risk-price degeneracy]\label{thm:finite}
Suppose $n=d=1$, $C=0$, and $\beta,\lambda\in C_b^\infty(\R)$. For some integer $m\ge1$, assume
\begin{equation}\label{eq:finitetype}
\inf_y\sum_{j=0}^m|\lambda^{(j)}(y)|^2>0.
\end{equation}
For every utility satisfying Assumption~\ref{ass:weak}, the value function has continuous derivatives
\[
V_x,\quad V_{xx},\quad V_y,\quad V_{xy},\quad V_{yy},\quad V_\tau,
\]
on $(0,\infty)\times\R\times(0,\infty)$, satisfies~\eqref{eq:HJB} classically, and converges locally uniformly to $U$ at the terminal time. Its marginal quantities $h,p,s$ are continuous, with $p=h_\ell$ and $s=h_y$, and satisfy the same gradient bounds. The closed-loop system with feedback $\vartheta^*=-X^*\lambda(Y)/p$ has a unique strong solution on the given probability space. Wealth is strictly positive and the strategy belongs to~\eqref{eq:admissible}. The optimal dual coefficient is $\nu^*=-s$, with $|\nu^*|\le K(T)$. Consequently, every $N\ge K(T)$ gives equality of truncated and untruncated dual values and uniqueness of the optimizers.
\end{theorem}
Condition~\eqref{eq:finitetype} permits sign changes in the risk price even though the factor volatility is identically one. The estimates common to the two main theorems are established in Section~\ref{sec:estimates}. Theorem~\ref{thm:regular} is proved in Sections~\ref{sec:classical}--\ref{sec:finance}, and Theorem~\ref{thm:finite} in Section~\ref{sec:finite}.

\subsection{Attainment under the exposure integrability constraint}
For deterministic investment opportunities we can dispense with the uniform risk-aversion bounds and characterize attainment by a terminal moment.
\begin{theorem}[Attainment for deterministic opportunities]\label{thm:L2}
Consider one traded Brownian risk with a bounded deterministic market price of risk $c_t$ on $[0,T]$. The filtration may also contain an independent factor Brownian motion. Let $U$ be a smooth, strictly increasing, strictly concave utility on $(0,\infty)$ with the Inada limits, and put
\[
Z_t=\cE\left(-\int_0^t c_u\dd W_u\right),\qquad I=(U')^{-1}.
\]
For the prescribed $x>0$, suppose a multiplier $z>0$ satisfies
\begin{equation}\label{eq:staticassumptions}
H=I(zZ_T),\qquad \E[Z_TH]=x,\qquad
\E|U(H)|+\E|\widetilde U(zZ_T)|<\infty.
\end{equation}
The value in the admissible class~\eqref{eq:admissible} equals $\E U(H)$ and is attained if and only if
\begin{equation}\label{eq:L2criterion}
H\in L^2(\Pp).
\end{equation}
When attained, the optimal terminal wealth, wealth process, and exposure are unique. Otherwise, admissible portfolios replicating bounded strictly positive terminal payoffs approach the value.
\end{theorem}
Theorem~\ref{thm:L2} is proved in Section~\ref{sec:attainment}. Theorem~\ref{thm:phase} gives a utility for which both attainment and nonattainment occur within a region where the value is finite and smooth.

\subsection{Scope and portfolio implications}
Condition~\eqref{eq:separation} requires $\operatorname{rank}C<n$. If $C$ has full column rank, then $\ker C=\{0\}$ and the condition cannot hold. A concrete example has $n=d+1$ and
\[
C=\bigl(\operatorname{diag}(\rho_1,\ldots,\rho_d)\ \ 0\bigr),
\qquad\lambda(y)=(\lambda_1(y),\ldots,\lambda_d(y),\epsilon)^\top,
\quad\epsilon>0.
\]
If $\max_i|\rho_i|<1$, then $|\Pi\lambda|\ge\epsilon$. The first $d$ risk prices may change sign, and the drift may be chosen as $\beta_i=-b_i\tanh y_i$. The final traded direction is risky and earns a risk premium, while its instantaneous covariance with factor innovations is zero. The unspanned factor covariance remains positive definite.

Projecting~\eqref{eq:introhedge} gives
\[
\left|\Pi\frac{\vartheta^*}{x}\right|\ge\frac\delta{a_+},
\qquad
\frac{\vartheta^*}{x}\in\operatorname{span}\bigl(\{\lambda(y)\}\cup\Ran C^\top\bigr).
\]
Thus at most $1+\operatorname{rank}C$ risky funds span the optimal position state by state. The funds may depend on the factor state, and their holdings may also depend on preferences and wealth. The optimal $\nu^*$ specifies a supporting martingale measure for a particular investor and initial state.

The nondegeneracy assumptions are sufficient conditions. For example, if $C=0$, $\lambda=0$, and utility is state-independent, square-integrable wealth is a martingale. Jensen's inequality gives $V=U$, attained by zero exposure. The bounded smooth drift assumptions exclude unbounded Ornstein--Uhlenbeck drifts such as $\beta(y)=-by$. Multidimensional factor covariance is constant in the basic model; the coordinate extension in the appendix treats suitable one-dimensional nonconstant diffusions.

State-dependent preferences also have a specified range. If $U_x(x,y)=x^{-\gamma(y)}$ with nonconstant $\gamma$, then $\nabla_yh_0=-\ell\nabla\gamma(y)$ is generally unbounded, so Assumption~\ref{ass:smooth} fails. The purchasing-power transformation with bounded smooth $g$ satisfies a different set of verifiable conditions, given in Section~\ref{sec:purchasing}. The power mixtures allow risk aversion to remain above one, remain below one, or cross one. Horizons may be arbitrarily large and finite, although constants generally depend on the horizon. Horizon-independent bounds are stated separately for scalar markets.

\section{The marginal equation and uniform a priori estimates}\label{sec:estimates}
\subsection{The logarithmic marginal transformation and principal matrix}
We first derive the equation formally in the classical setting, then solve it as an independent Cauchy problem. Put $u=V_x$. Then
\[
u_x=\frac ux p,\qquad
u_{xx}=\frac u{x^2}(p_\ell+p^2-p),\qquad
\nabla_yu=us,
\qquad
\frac{|\lambda u+C^\top\nabla_yu|^2}{2u_x}
=\frac{xu|k|^2}{2p}.
\]
Differentiating~\eqref{eq:HJB} in $x$ and dividing by $u$ yields
\begin{equation}\label{eq:hPDE}
h_\tau=\frac{|k|^2}{2p^2}h_{\ell\ell}
-\frac{(Ck)\cdot\nabla_yh_\ell}{p}
+\tfrac12\Delta_yh+F(y,p,s),
\qquad h(0)=h_0,
\end{equation}
where
\begin{equation}\label{eq:AF}
\mathsf A=\frac12
\begin{pmatrix}|k|^2/p^2&-(Ck)^\top/p\\-Ck/p&I_d\end{pmatrix},
\qquad
F=\beta\cdot s+\tfrac12|s|^2-\tfrac12|k|^2(1+p^{-1}).
\end{equation}
Thus $h_\tau=\mathsf A:D^2h+F$. In the smooth-data construction, a classical branch is understood to have bounded $h-h_0$ and bounded spatial derivatives through the orders used below on each compact time interval of existence. The function $h$ itself may grow linearly in $\ell$. For $\xi=(\xi_0,\xi_y)$,
\begin{equation}\label{eq:quadratic}
2\xi^\top\mathsf A\xi
=\left|\frac{k}{p}\xi_0-C^\top\xi_y\right|^2+|D^\top\xi_y|^2,
\qquad
\det\mathsf A=\frac{k^\top(I_n-C^\top C)k}{2^{d+1}p^2}.
\end{equation}
The determinant follows from the Schur complement of the lower-right block. Since $\norm C_{\rm op}<1$, for $p\ne0$ the principal matrix is positive definite exactly when $k\ne0$.

\subsection{Exact equations for the gradients}
Regard $\mathsf A,F$ as functions of $(y,p,s)$ and define
\[
\cL_h=\mathsf A:D^2+b_0\partial_\ell+b_y\cdot\nabla_y,
\quad b_0=\mathsf A_p:D^2h+F_p,
\quad (b_y)_i=\mathsf A_{s_i}:D^2h+F_{s_i}.
\]
The drifts are explicitly
\begin{align}\label{eq:drifts}
b_0&=-\frac{|k|^2}{p^3}p_\ell
+\frac{(Ck)\cdot\nabla_yp}{p^2}+\frac{|k|^2}{2p^2},\notag\\
b_y&=\frac{Ck}{p^2}p_\ell-\frac{CC^\top}{p}\nabla_yp
+\beta+s-(1+p^{-1})Ck.
\end{align}
Set $\lambda_i=\partial_{y_i}\lambda$ and $\beta_i=\partial_{y_i}\beta$. For a scalar function $w$, write
\[
\mathcal Q_w=\frac{k}{p}w_\ell-C^\top\nabla_yw.
\]
\begin{lemma}[Equations for the marginal gradients]\label{lem:gradient}
Every classical solution with $p<0$ satisfies
\begin{align}\label{eq:gradient}
(\partial_\tau-\cL_h)p&=0,\notag\\
(\partial_\tau-\cL_h)s_i
&=\frac{\lambda_i\cdot\mathcal Q_p}{p}
+\beta_i\cdot s-(1+p^{-1})k\cdot\lambda_i.
\end{align}
\end{lemma}
\begin{proof}
The coefficients have no explicit dependence on $\ell$, so all chain-rule terms from differentiation in $\ell$ enter the linearized drift. Differentiation in $y_i$ also produces the explicit derivatives at fixed $p,s$,
\[
\mathsf A_{y_i}:D^2h
=\frac{k\cdot\lambda_i}{p^2}p_\ell
-\frac{(C\lambda_i)\cdot\nabla_yp}{p},
\qquad
F_{y_i}=\beta_i\cdot s-(1+p^{-1})k\cdot\lambda_i.
\]
Combining these expressions with $\partial_{y_i}p=\partial_\ell s_i$ proves both equations.
\end{proof}

\begin{proposition}[Risk-aversion interval and joint gradient bound]\label{prop:gradientbound}
On each compact time interval of a smooth-data classical branch,
\begin{equation}\label{eq:gradientbound}
-a_+\le p\le-a_-,\qquad p^2+|s|^2\le K(\tau)^2.
\end{equation}
The constant in the second estimate uses neither a positive lower bound on $|k|$ nor higher-order derivative bounds for utility.
\end{proposition}
\begin{proof}
The first equation in~\eqref{eq:gradient} has no zeroth-order term, and the constants $-a_+$ and $-a_-$ are solutions. On an existing compact time strip the linearized coefficients are bounded. Add $\varepsilon e^{A\tau}(1+\ell^2+|y|^2)$, apply the maximum principle on expanding spatial balls, and let $\varepsilon\downarrow0$. This preserves the interval. The barrier exponent $A$ may depend on the drift bounds of that strip; the resulting interval bounds do not depend on $A$.

Set $\mathcal R=p^2+|s|^2$. The product rule for the second-order operator and~\eqref{eq:quadratic} give
\begin{align}\label{eq:Bernstein}
(\partial_\tau-\cL_h)\mathcal R
={}&-|\mathcal Q_p|^2-|D^\top\nabla_yp|^2
-\sum_{i=1}^d\bigl(|\mathcal Q_{s_i}|^2+|D^\top\nabla_ys_i|^2\bigr)\notag\\
&+\frac2p(J_\lambda s)\cdot\mathcal Q_p
+2s^\top J_\beta^\top s
-2(1+p^{-1})k\cdot(J_\lambda s).
\end{align}
The Hessian term outside the negative squares satisfies
\[
\frac2{|p|}|J_\lambda s|\,|\mathcal Q_p|
\le\tfrac12|\mathcal Q_p|^2+\frac{2L^2}{a_-^2}|s|^2.
\]
Since $|k|\le M+c|s|$, we also have
\[
2|1+p^{-1}|\,|k|\,|J_\lambda s|
\le2MLm_a|s|+2cLm_a|s|^2
\le E_0+(1+2cLm_a)|s|^2.
\]
Discarding the remaining nonpositive terms gives
\[
(\partial_\tau-\cL_h)\mathcal R\le\Gamma\mathcal R+E_0.
\]
Initially $\mathcal R\le a_+^2+S_0^2$. Comparison with $r'=\Gamma r+E_0$ gives~\eqref{eq:K}. Whole-space comparison uses the same localization as the interval argument.
\end{proof}

\subsection{Divergence form, function bounds, and a time modulus}
Equation~\eqref{eq:hPDE} has the exact divergence form
\begin{equation}\label{eq:flux}
h_\tau=\Div\mathcal J+F,
\qquad
\mathcal J=\begin{pmatrix}-|k|^2/(2p)\\s/2\end{pmatrix},
\qquad
\mathsf B=D_{(p,s)}\mathcal J
=\begin{pmatrix}|k|^2/(2p^2)&-(Ck)^\top/p\\0&I_d/2\end{pmatrix}.
\end{equation}
The divergence acts on all $(\ell,y)$ coordinates. The matrix $\mathsf B$ is generally nonsymmetric; its symmetric part is $\mathsf A$.
\begin{lemma}[Divergence equations for the marginal gradients]\label{lem:divergence}
The gradient components of the solution satisfy
\begin{align}\label{eq:divgradient}
p_\tau-\Div(\mathsf B\nabla p)&=\Div\begin{pmatrix}F\\0\end{pmatrix},\notag\\
(s_i)_\tau-\Div(\mathsf B\nabla s_i)
&=\Div\begin{pmatrix}-k\cdot\lambda_i/p\\F e_i\end{pmatrix}.
\end{align}
Here $e_i$ is the $i$th coordinate vector in $\R^d$.
\end{lemma}
\begin{proof}
Differentiate~\eqref{eq:flux} in $\ell$ and $y_i$. Differentiation of the flux through its gradient variables gives $\mathsf B\nabla p$ or $\mathsf B\nabla s_i$. Its explicit $y_i$ derivative at fixed gradient is $(-k\cdot\lambda_i/p,0)^\top$. The remaining source terms are the displayed divergences. The calculation retains the full nonsymmetric flux Jacobian.
\end{proof}

For smooth initial data, let
\[
C_0=\norm{\mathsf A(y,\nabla h_0):D^2h_0+F(y,\nabla h_0)}_\infty.
\]
Since the equation does not contain $h$ itself, $h_0+C_0\tau$ and $h_0-C_0\tau$ are a supersolution and a subsolution, respectively. Hence
\begin{equation}\label{eq:height}
|h-h_0|\le C_0\tau.
\end{equation}
If two initial functions have a bounded difference, the same comparison gives
\begin{equation}\label{eq:contraction}
\sup_{0\le\tau\le T}\|h^1(\tau)-h^2(\tau)\|_\infty
\le\|h_0^1-h_0^2\|_\infty.
\end{equation}
Comparison is applied to bounded differences. Along the segment between two gradients, $p$ remains negative and the principal matrix remains nonnegative by~\eqref{eq:quadratic}. The localized maximum principle therefore applies.

\begin{lemma}[A time modulus independent of higher initial derivatives]\label{lem:timemodulus}
Suppose a family of smooth solutions on $[0,T]$ has common upper bounds on $|\nabla h|$, $|\beta|$, $|\lambda|$, and $\|C\|_{\rm op}$, and satisfies $-p\ge a_->0$ with the same $a_-$ throughout the family. There is a common constant $A_T$ such that
\begin{equation}\label{eq:timemodulus}
\sup_z|h(z,t)-h(z,s)|\le A_T\bigl(\sqrt{|t-s|}+|t-s|\bigr),
\qquad z=(\ell,y).
\end{equation}
\end{lemma}
\begin{proof}
By~\eqref{eq:flux}, the flux $\mathcal J$ and source $F$ are uniformly bounded. Convolve in space with a compactly supported mollifier of radius $r$. The average changes between $s$ and $t$ by at most $A|t-s|(r^{-1}+1)$. The gradient bound makes each difference between an average and its point value at most $Kr$. For $|t-s|\le1$, choose $r=\sqrt{|t-s|}$. Partitioning longer time intervals into pieces of length at most one proves the estimate after increasing the constant.
\end{proof}

\section{Classical construction in nondegenerate markets}\label{sec:classical}
\subsection{Function spaces for the local Cauchy problem}
For noninteger $r>0$, let $bc^r(\R^{1+d})$ be the closure of $C_b^\infty$ in the norm of $C_b^r$. Higher bounded H\"older regularity implies membership in every strictly lower-exponent little-H\"older space. We use the dense Banach pair
\begin{equation}\label{eq:spaces}
E_0^\eta=bc^{2+\eta}(\R^{1+d}),\qquad
E_1^\eta=bc^{4+\eta}(\R^{1+d}),\qquad 0<\eta<\alpha.
\end{equation}
A strict solution is a function in $C([0,t_0];E_1^\eta)\cap C^1([0,t_0];E_0^\eta)$ that satisfies its equation in $E_0^\eta$.

We use the local existence theorem of Lunardi \cite[Theorem~8.1.1, p.~290]{Lun95} in the following form. Let $E_1$ be densely and continuously embedded in $E_0$, let $\mathcal O\subset E_1$ be open, and let $\mathcal F:[0,T]\times\mathcal O\to E_0$ be continuously Fr\'echet differentiable in $f$. Suppose $D_f\mathcal F(t,f)$ is sectorial on $E_0$ with domain $E_1$ and graph norm equivalent to the $E_1$ norm. Assume also that $\mathcal F,D_f\mathcal F$ are locally Lipschitz in $f$ and locally H\"older continuous in $t$ in their respective Banach norms. Every compatible initial value then gives a local strict solution. Density makes the compatibility condition $\mathcal F(0,f_0)\in\overline{E_1}^{E_0}$ automatic. The theorem also gives uniqueness in a weighted positive-time H\"older class; we additionally use the maximum principle for uniqueness in the classical class with bounded differences considered here.

Put $f=h-h_0$ and define
\begin{equation}\label{eq:nonlinear}
\mathcal F(f)=\mathsf A(y,\nabla h_0+\nabla f):D^2(h_0+f)
+F(y,\nabla h_0+\nabla f).
\end{equation}
Consider the open subset of $E_1^\eta$ specified by
\begin{equation}\label{eq:openset}
\sup_{\ell,y}(h_0+f)_\ell<0,
\qquad
\inf_{\ell,y}|\lambda+C^\top\nabla_y(h_0+f)|>0.
\end{equation}
In a small neighborhood of each point, the gradients have a common upper bound and both separation conditions have a common positive margin. The principal matrix is therefore uniformly positive definite.

\begin{lemma}[Local strict solution]\label{lem:local}
Under Assumption~\ref{ass:smooth}, suppose
\[
\inf_{\ell,y}|\lambda(y)+C^\top\nabla_yh_0(\ell,y)|>0.
\]
For sufficiently small $\eta>0$, equation~\eqref{eq:hPDE} then has a local strict solution $f=h-h_0$. Every strong $E_1^\eta$ endpoint trace satisfying~\eqref{eq:openset} can be used to restart the equation.
\end{lemma}
\begin{proof}
The H\"older product estimate and Taylor's formula for smooth compositions show that~\eqref{eq:nonlinear} maps $E_1^\eta$ into $E_0^\eta$, is continuously Fr\'echet differentiable, and has a locally Lipschitz derivative on small bounded neighborhoods in the open set. Its derivative is
\[
D\mathcal F(f)v=\mathsf A:D^2v+b_0v_\ell+b_y\cdot\nabla_yv,
\]
with coefficients in $bc^{2+\eta}$. Although $h_0$ itself may be unbounded, the map uses only its bounded derivatives.

We verify the operator domain. The realization of the preceding elliptic operator $P$ on $bc^\eta$ is sectorial with domain $bc^{2+\eta}$ and equivalent graph norm; see Lunardi \cite[Theorems~3.1.14--3.1.15 and Corollary~3.1.16, pp.~87--90]{Lun95}. The part of $P$ on its domain, endowed with the graph norm, has the restricted resolvent. The identity $P(z-P)^{-1}=(z-P)^{-1}P$ preserves the sectorial bounds in that norm.

The domain of this part is
\[
\{v\in bc^{2+\eta}:Pv\in bc^{2+\eta}\}=bc^{4+\eta}.
\]
To prove the equality, take difference quotients twice in the elliptic equation and apply the same Schauder estimate successively. The commutators contain bounded coefficient derivatives through order two and lower-order derivatives of $v$. Interpolation absorbs the latter and yields
\begin{equation}\label{eq:graphnorm}
\|v\|_{C_b^{4+\eta}}
\le A\bigl(\|Pv\|_{C_b^{2+\eta}}+\|v\|_\infty\bigr).
\end{equation}
Smooth approximation and resolvent difference estimates give the corresponding little-H\"older conclusion. The reverse inclusion follows from the product rule. Thus the domain of $D\mathcal F(f)$ on $E_0^\eta$ is exactly $E_1^\eta$. The ellipticity constants and coefficient norms are locally uniform, so the resolvent and graph-norm constants can be chosen locally uniformly as well.

The time conditions are automatic for the autonomous equation, and the initial value $f_0=0$ lies in~\eqref{eq:openset}. The local theorem gives a strict solution. The same mapping and sectoriality arguments apply at every stated strong endpoint. Linearizing the difference of two solutions along the gradient and Hessian segments gives bounded coefficients and a nonnegative principal matrix. The maximum principle makes a bounded difference with zero initial value identically zero.
\end{proof}

\subsection{Scalar interior estimates and whole-space regularity}
Write $Q_r(z_0,t_0)=B_r(z_0)\times(t_0-r^2,t_0)$ and use the parabolic distance $|z-z'|+|t-t'|^{1/2}$ in H\"older seminorms.
\begin{lemma}[Scalar estimate with a bounded divergence source]\label{lem:holder}
Let $w\in L^\infty(Q_{2r})\cap L_t^2H_z^1(Q_{2r})$ be a weak solution of
\[
w_t-\Div(B\nabla w)=\Div J,
\quad |B|\le\Lambda,\quad \xi^\top B\xi\ge\kappa|\xi|^2,
\quad J\in L^\infty.
\]
For measurable $B$, the weak solution has a continuous representative, still denoted by $w$, for which the following estimate holds with $\gamma\in(0,1)$ and $A<\infty$ depending only on dimension, $\kappa$, and $\Lambda$.
\begin{equation}\label{eq:holder}
r^\gamma[w]_{C^{\gamma,\gamma/2}(Q_r)}
\le A\bigl(\|w\|_{L^\infty(Q_{2r})}+r\|J\|_{L^\infty(Q_{2r})}\bigr).
\end{equation}
\end{lemma}
\begin{proof}
This is the bounded-source case of the scalar local H\"older theorem of Aronson and Serrin \cite{AS67}; an explicit statement under the original structural assumptions is also given by Aronson \cite[p.~7]{Aronson16}. Choose divergence flux $\mathcal A(z,t,u,q)=Bq+J$ and zero nondiffergence source. Then
\[
q\cdot\mathcal A\ge\tfrac\kappa2|q|^2-\frac{|J|^2}{2\kappa},
\qquad |\mathcal A|\le\Lambda|q|+|J|.
\]
The lower-order structural coefficients multiplying $u$ can all be set to zero. The two inhomogeneous structural functions can be taken as $|J|/\sqrt{2\kappa}$ and $|J|$. They are bounded and satisfy the local mixed-integrability requirements of the original theorem. These inequalities use no symmetry of $B$. With truncation test function $(w-a)_+\zeta^2$, the source term is controlled by
\[
|J\cdot\nabla(w-a)_+|\zeta^2
\le\tfrac\kappa2|\nabla(w-a)_+|^2\zeta^2
+C_\kappa|J|^2\mathbf1_{\{w>a\}}\zeta^2.
\]
Scalar iteration gives the estimate on a unit cylinder. Under $z=z_0+r\widehat z$ and $t=t_0+r^2\widehat t$, the vector source becomes $rJ$, giving~\eqref{eq:holder}.
\end{proof}

Suppose the maximal classical branch has endpoint $T_*<\infty$ and $|k|\ge\delta_*>0$ on $[0,T_*)$. By~\eqref{eq:quadratic} and the gradient bound,
\[
\det\mathsf A\ge\frac{(1-c^2)\delta_*^2}{2^{d+1}a_+^2},
\qquad
\tr\mathsf A\le\tfrac12\left(d+\frac{(M+cK(T_*))^2}{a_-^2}\right).
\]
Dividing the determinant lower bound by the $d$th power of the trace upper bound gives a positive lower bound on the least eigenvalue. Hence $\mathsf B$ is bounded and uniformly coercive. The vector sources in~\eqref{eq:divgradient} are uniformly bounded; their pointwise divergences need not be controlled. Applying Lemma~\ref{lem:holder} separately to $p,s_1,\ldots,s_d$ yields uniform whole-space parabolic H\"older bounds on every $[\varepsilon,T_*)$. Each application is scalar, with the coefficients of the actual solution.

Localizing the whole-space Schauder estimate of Lunardi \cite[Theorem~5.1.10, p.~192]{Lun95} gives the following interior estimate. If
\[
w_t-a^{ij}w_{ij}-b^iw_i=f
\]
is uniformly parabolic on $Q_{2r}$ and its coefficients and $f$ belong to $C^{\theta,\theta/2}$, then
\begin{equation}\label{eq:schauder}
\|w\|_{C^{2+\theta,1+\theta/2}(Q_r)}
\le A_r\bigl(\|w\|_{L^\infty(Q_{2r})}+\|f\|_{C^{\theta,\theta/2}(Q_{2r})}\bigr).
\end{equation}
This local form follows by nested space-time cutoffs, extension of the coefficients preserving ellipticity, and H\"older interpolation to absorb the first-order cutoff terms. The constant depends on the ellipticity bounds, coefficient H\"older norms, dimension, and $r$. It requires no data beyond the upper endpoint of the cylinder.

Choose $0<\theta<\min\{\alpha,\gamma\}$. The gradient estimates give uniform parabolic $\theta$-H\"older bounds for $\mathsf A$ and $F$. On a cylinder centered in space at $(\ell_0,y_0)$, subtract $h_0(\ell_0,y_0)$ from $h$. The height bound~\eqref{eq:height} and the global Lipschitz bound on $h_0$ control this difference on the cylinder. Estimate~\eqref{eq:schauder} applied to~\eqref{eq:hPDE} now bounds $D^2h$ and $h_\tau$ in the parabolic $\theta$-H\"older norm.

For a spatial multi-index $I$ of order $j=1,2,3$, the differentiated equation has the form $(\partial_\tau-\cL_h)D^Ih=R_I$. The term $\mathsf A:D^2D^Ih$ contains the derivatives of order $j+2$. Differentiating the dependence of $\mathsf A,F$ on $\nabla h$ puts the terms linear in $\nabla D^Ih$ from that dependence into the drift~\eqref{eq:drifts}. The remaining products in $R_I$ contain spatial derivatives of $h$ of order at most $j+1$ and derivatives of the market coefficients of order at most $j$. Thus a parabolic $\theta$-H\"older bound through order $j+1$ bounds both this source and the drift. Applying~\eqref{eq:schauder} on a smaller cylinder bounds derivatives through order $j+2$. Spatial difference quotients justify each differentiation before the new derivative is known to exist. The three steps give bounds through order five. Equation~\eqref{eq:hPDE} also bounds two spatial derivatives of $h_\tau$.

On nested positive-time strips, for some $\theta>0$,
\begin{equation}\label{eq:highbounds}
\sup_{\varepsilon\le\tau<T_*}
\bigl(\|f(\tau)\|_{C_b^{5+\theta}}+\|f_\tau(\tau)\|_{C_b^{2+\theta}}\bigr)<\infty,
\qquad f=h-h_0.
\end{equation}
Indeed, $\nabla h_0\in C_b^{4+\alpha}$ controls its derivatives through order five, and~\eqref{eq:height} bounds $f$ itself. Taking the supremum over centers of fixed-radius cylinders gives the whole-space norms, with distant point pairs controlled by the derivative suprema. The constants may depend on higher derivatives of the data and on $\varepsilon$, and are uniform as $\tau\uparrow T_*$.

\subsection{Strong endpoint traces and continuation}
\begin{lemma}\label{lem:endpoint}
Suppose~\eqref{eq:highbounds} holds, $p\le-a_-$, and $|k|\ge\delta_*>0$ before the endpoint. For every $0<\eta<\alpha$ there is $f_*\in bc^{4+\eta}$ satisfying~\eqref{eq:openset} such that
\begin{equation}\label{eq:endpoint}
f(\tau)\to f_*\ \text{in }bc^{4+\eta},\qquad
f_\tau(\tau)\to\mathcal F(f_*)\ \text{in }bc^{2+\eta}.
\end{equation}
\end{lemma}
\begin{proof}
For $\varepsilon\le s<t<T_*$, the time-derivative bound gives
$\|f(t)-f(s)\|_{C_b^{2+\theta}}\le A|t-s|$.
The difference also has a uniform $C_b^{5+\theta}$ bound. H\"older interpolation \cite[Proposition~1.1.3 and Section~1.2]{Lun95} yields
\begin{equation}\label{eq:interpolation}
\|f(t)-f(s)\|_{C_b^{4+\eta}}
\le A_\eta|t-s|^{(1+\theta-\eta)/3}.
\end{equation}
The weight is determined by $4+\eta=a(2+\theta)+(1-a)(5+\theta)$. Since $\eta<\alpha<1$, it is positive for the exponent used in the local Cauchy problem, regardless of the size of $\theta$. Each $f(t)$ belongs to $bc^{4+\eta}$ by its higher spatial regularity. Completeness gives the strong limit, and uniform gradient convergence preserves both margins in~\eqref{eq:openset}. Continuity of the map~\eqref{eq:nonlinear} at this limit proves the convergence of $f_\tau$.
\end{proof}

\begin{proposition}[Continuation of the uniformly parabolic branch]\label{prop:continuation}
Under Assumption~\ref{ass:smooth} and $\inf|k_0|>0$, a finite maximal uniformly parabolic existence time $T_*<\infty$ implies
\begin{equation}\label{eq:alternative}
\liminf_{\tau\uparrow T_*}\inf_{\ell,y}|k(\ell,y,\tau)|=0.
\end{equation}
Under~\eqref{eq:separation}, the classical branch exists on every finite horizon and satisfies~\eqref{eq:hightrace}.
\end{proposition}
\begin{proof}
If~\eqref{eq:alternative} fails, the earlier compact time strips and the positive lower bound near the endpoint give a positive margin throughout $[0,T_*)$. The preceding two subsections provide a strong trace, and Lemma~\ref{lem:local} restarts the solution, a contradiction. The separation condition gives
\[
\Pi k=\Pi\lambda,\qquad |k|\ge|\Pi\lambda|\ge\delta,
\]
which excludes a finite maximal time. The initial strict solution, positive-time estimates, and~\eqref{eq:interpolation} give high-order strong continuity. The maximum principle makes constructions on different horizons agree on their common intervals.
\end{proof}
The criterion allows the infimum to approach zero along states escaping to infinity. It concerns continuation of the uniformly parabolic branch. Finite-order degeneracy is treated separately in Section~\ref{sec:finite}.

\subsection{Coefficient comparison and uniform intervals for one correlated factor}\label{sec:scalar}
Let $n=d=1$, $0<|\rho|<1$, and $C=\rho$. Define
\begin{equation}\label{eq:cg}
c_\rho=\beta'-\lambda'/\rho,\qquad
g_\rho=\lambda\lambda'/\rho-(\beta\lambda)'-\lambda''/2,
\qquad k_0=\lambda+\rho h_{0y}.
\end{equation}
\begin{lemma}\label{lem:premium}
Every classical branch satisfies
\begin{equation}\label{eq:premium}
(\partial_\tau-\cL_h)k=c_\rho k+g_\rho.
\end{equation}
\end{lemma}
\begin{proof}
Since $k=\lambda+\rho s$, the gradient equation gives
\begin{align*}
(\partial_\tau-\cL_h)k
={}&\frac{\rho\lambda'}p\left(\frac{k}{p}p_\ell-\rho p_y\right)
+\rho\beta's-\rho k\lambda'(1+p^{-1})
-\tfrac12\lambda''-b_y\lambda'.
\end{align*}
Substituting $b_y=\rho kp_\ell/p^2-\rho^2p_y/p+\beta+s-\rho k(1+p^{-1})$ cancels the Hessian terms and the terms involving $\rho k(1+p^{-1})$, leaving
$\rho\beta's-(\beta+s)\lambda'-\lambda''/2$.
Substituting $\rho s=k-\lambda$ proves the claim.
\end{proof}

\begin{theorem}[Scalar nondegeneracy conditions]\label{thm:scalar}
Under Assumption~\ref{ass:smooth}, suppose there are $e\in\{-1,1\}$ and $\delta_0>0$ such that
\[
e k_0\ge\delta_0,\qquad e g_\rho\ge0.
\]
The smooth-preference conclusions of Theorem~\ref{thm:regular} hold, with its lower bound on $|k|$ replaced by
\begin{equation}\label{eq:signedbound}
e k\ge\delta_0e^{-\|c_\rho^-\|_\infty\tau}.
\end{equation}
Alternatively, if constants $0<\underline k\le\overline k$ satisfy
\begin{equation}\label{eq:barriers}
\underline k\le k_0\le\overline k,\qquad
c_\rho\underline k+g_\rho\ge0,\qquad
c_\rho\overline k+g_\rho\le0,
\end{equation}
then $\underline k\le k\le\overline k$ on every horizon, and the optimal dual coefficient has the uniform bound
\begin{equation}\label{eq:uniformcap}
|\nu^*|\le
\frac{\sqrt{1-\rho^2}}{|\rho|}
\sup_{y,\,a\in[\underline k,\overline k]}|a-\lambda(y)|.
\end{equation}
\end{theorem}
\begin{proof}
Write $c_\rho^\pm=\max\{\pm c_\rho,0\}$ and put $m(\tau)=\delta_0\exp(-\|c_\rho^-\|_\infty\tau)$. Equation~\eqref{eq:premium} gives
\begin{equation*}
(\partial_\tau-\cL_h-c_\rho)(ek-m)
=e g_\rho+(c_\rho+\|c_\rho^-\|_\infty)m\ge0\,.
\end{equation*}
The initial difference is nonnegative. Multiplication by $\exp(-\|c_\rho^+\|_\infty\tau)$ makes the reaction coefficient nonpositive, and the drift is bounded on each compact time strip of the branch. Whole-space comparison proves~\eqref{eq:signedbound}. Under~\eqref{eq:barriers}, the constants $\underline k$ and $\overline k$ are a subsolution and a supersolution of~\eqref{eq:premium}. Both comparisons give a positive lower bound on $|k|$ on each finite horizon, so Proposition~\ref{prop:continuation} gives global continuation. Section~\ref{sec:finance} verifies the financial conclusions. Finally, $s=(k-\lambda)/\rho$ and~\eqref{eq:nustar} give~\eqref{eq:uniformcap}.
\end{proof}

The constant conditions also admit an exact necessity statement. In the following result, assume further that $\beta,\lambda\in C_b^\infty$. Fix $0<\underline k<\overline k$ and suppose $\lambda(y)\in[\underline k,\overline k]$. Let $\mathcal U_{\underline k,\overline k}$ consist of all state-dependent utilities satisfying the smooth-preference conditions and having initial $k_0$ in this interval. Individual utilities may have different finite derivative bounds and risk-aversion bounds.
\begin{theorem}[A necessary and sufficient uniform interval condition]\label{thm:interval}
The interval $[\underline k,\overline k]$ is preserved by the classical branch for every $U\in\mathcal U_{\underline k,\overline k}$ if and only if
\begin{equation}\label{eq:intervaliff}
c_\rho(y)\underline k+g_\rho(y)\ge0,\qquad
c_\rho(y)\overline k+g_\rho(y)\le0\quad(y\in\R).
\end{equation}
When these conditions hold, the classical value and optimal portfolio exist on every finite horizon for each utility in the class, and~\eqref{eq:uniformcap} holds uniformly over horizons and the preference class.
\end{theorem}
\begin{proof}
Sufficiency follows from Theorem~\ref{thm:scalar}. Suppose $c_\rho(y_0)\underline k+g_\rho(y_0)<0$ at some $y_0$. Choose a smooth compactly supported cutoff $\chi$, equal to one near $y_0$, with $0\le\chi\le1$. Set
\[
k_0(y)=\chi(y)\underline k+(1-\chi(y))\lambda(y),
\qquad \psi'(y)=\frac{k_0(y)-\lambda(y)}\rho.
\]
Since $\psi'$ has compact support, it has a bounded smooth antiderivative. Choose a smooth nonhomothetic utility $U_0$ satisfying the required conditions, such as the two-power utility in Appendix~\ref{app:preferences}, and put $U(x,y)=e^{\psi(y)}U_0(x)$. This utility belongs to the specified class and realizes the chosen $k_0$. Near $y_0$, $k_0$ equals $\underline k$ and all its spatial derivatives vanish. The initial strict solution is differentiable in time, so
\[
k_\tau(\ell,y_0,0)=c_\rho(y_0)\underline k+g_\rho(y_0)<0.
\]
The solution immediately crosses the lower endpoint, a contradiction. If the upper inequality fails, replace $\underline k$ by $\overline k$ in the construction to obtain the same contradiction.
\end{proof}
The necessity statement quantifies over state-dependent preferences. For a fixed state-independent utility, the initial quantity $k_0=\lambda$ is prescribed, and~\eqref{eq:intervaliff} remains a sufficient condition.

An explicit market family is
\begin{equation}\label{eq:tanh}
\beta=0,\qquad \lambda(y)=a+b\tanh(\omega y),\qquad
\omega>0,\quad \rho b>0,\quad a>|b|+|\rho|\omega.
\end{equation}
Writing $t_y=\tanh(\omega y)$ gives
\[
c_\rho=-\lambda'/\rho,\qquad
g_\rho=\frac{\lambda'}\rho\{a+(b+\rho\omega)t_y\},\qquad
\lambda'/\rho>0.
\]
Since $|b+\rho\omega|=|b|+|\rho|\omega$, we can choose
\[
\underline k=a-|b|-|\rho|\omega,\qquad
\overline k=a+|b|+|\rho|\omega.
\]
For state-independent utility, $k_0=\lambda$ lies in this interval. Hence
\begin{equation}\label{eq:tanhbounds}
\frac{a-|b|-|\rho|\omega}{a_+}
\le\frac{\vartheta^*}{x}\le
\frac{a+|b|+|\rho|\omega}{a_-},
\qquad
|\nu^*|\le\sqrt{1-\rho^2}\left(\frac{2|b|}{|\rho|}+\omega\right).
\end{equation}
The same conclusion holds for state-dependent utility whose initial $k_0$ lies in the displayed interval. For state-independent preferences satisfying Assumption~\ref{ass:weak}, Theorem~\ref{thm:weak} gives these conclusions under the same market conditions.

In arbitrary dimensions, on a given horizon $T$, suppose
\begin{equation}\label{eq:smallC}
\lambda_0=\inf_y|\lambda(y)|>0,\qquad cK(T)<\lambda_0,
\end{equation}
which gives $|k|\ge\lambda_0-cK(T)>0$. Proposition~\ref{prop:continuation} and the subsequent verification yield all conclusions on that horizon. This condition provides a finite-horizon neighborhood of zero covariance.

\section{Optimal wealth, convex duality, and utility approximation}\label{sec:finance}
\subsection{Recovering the value from its marginal function}
First impose Assumption~\ref{ass:smooth} and let $h$ be the solution constructed in the preceding section. Set
\[
u(x,y,\tau)=e^{h(\log x,y,\tau)},\qquad
\widehat p(x,y,\tau)=p(\log x,y,\tau),\qquad
\widehat k(x,y,\tau)=k(\log x,y,\tau).
\]
Let $a(y,\tau)$ solve the linear Cauchy problem
\begin{equation}\label{eq:integrationconstant}
a_\tau=\tfrac12\Delta_ya+\beta\cdot\nabla_ya
-\frac{e^{h(0,y,\tau)}|k(0,y,\tau)|^2}{2p(0,y,\tau)},
\qquad a(y,0)=U(1,y)
\end{equation}
and define
\begin{equation}\label{eq:recover}
\widehat V(x,y,\tau)=a(y,\tau)+\int_1^x u(r,y,\tau)\dd r.
\end{equation}
The source is bounded on every finite horizon and has the required H\"older regularity. Thus $a$ is supplied by linear parabolic theory or the Feynman--Kac formula.

\begin{lemma}\label{lem:recover}
The function~\eqref{eq:recover} satisfies~\eqref{eq:HJB} with initial value $U$, and
\[
\widehat V_x=u>0,\qquad \widehat V_{xx}=u\widehat p/x<0,
\qquad \nabla_y\widehat V_x=u\,s(\log x,y,\tau).
\]
For every finite $T$, there are $A,N_0<\infty$ such that
\begin{align}\label{eq:growth}
|\widehat V(x,y,\tau)|+u(x,y,\tau)&\le A(1+x^{N_0}+x^{-N_0}),\notag\\
|\widetilde U(z,y)|&\le A(1+z^{N_0}+z^{-N_0}),\qquad
U^+(x,y)\le A(1+x),
\end{align}
uniformly over the factor state and $0\le\tau\le T$.
\end{lemma}
\begin{proof}
Reversing the marginal transformation yields
\[
u_\tau=\tfrac12\Delta_yu+\beta\cdot\nabla_yu
-\partial_x\left(\frac{|\lambda u+C^\top\nabla_yu|^2}{2u_x}\right).
\]
Thus the HJB residual of $\widehat V$ is independent of $x$. At $x=1$, equation~\eqref{eq:integrationconstant} makes it zero. The fundamental theorem of calculus gives the initial value and the stated derivatives.

Boundedness of $h_0(0,y)$ gives positive uniform lower and upper bounds on $U_x(1,y)$. Integrating the risk-aversion interval gives, for $x\ge1$,
\[
U_x(1,y)x^{-a_+}\le U_x(x,y)\le U_x(1,y)x^{-a_-}.
\]
For $0<x\le1$, the endpoint exponents are exchanged. The height estimate~\eqref{eq:height} then bounds $u$, and integration in~\eqref{eq:recover} gives two-sided polynomial growth bounds for $\widehat V$. Logarithmic terms are dominated by a slightly larger power. The inverse marginal $I(z,y)=(U_x(\cdot,y))^{-1}(z)$ also has finite power bounds at both endpoints. The identity $\widetilde U(z,y)=U(I(z,y),y)-zI(z,y)$ gives the conjugate bound. Finally, for $x\ge1$, concavity gives
$U(x,y)\le U(1,y)+U_x(1,y)(x-1)$. Monotonicity treats $x\le1$, proving the uniform linear bound on the positive part.
\end{proof}

\subsection{Optimal wealth and marginal density on the given probability space}
Define the proportional exposure
\begin{equation}\label{eq:kappa}
\kappa(\ell,y,\tau)=-\frac{k(\ell,y,\tau)}{p(\ell,y,\tau)}.
\end{equation}
It is bounded on every finite strip and, for smooth data, has the required local Lipschitz regularity. Couple the factor equation with
\begin{equation}\label{eq:logwealth}
\dd\ell_t^*=
\left(\kappa(\ell_t^*,Y_t,T-t)\cdot\lambda(Y_t)
-\tfrac12|\kappa(\ell_t^*,Y_t,T-t)|^2\right)\dd t
+\kappa(\ell_t^*,Y_t,T-t)^\top\dd W_t
\end{equation}
and take $\ell_0^*=\log x$. Local Lipschitz regularity gives a pathwise unique local strong solution, and bounded drift and diffusion exclude finite-time explosion. Put $X_t^*=e^{\ell_t^*}$. Then $X_t^*>0$, and $\vartheta_t^*=X_t^*\kappa_t$ satisfies the original wealth equation.

For every $q>0$, the bounded logarithmic drift and martingale quadratic variation imply
\begin{equation}\label{eq:wealthmoments}
\E\sup_{0\le t\le T}\bigl((X_t^*)^q+(X_t^*)^{-q}\bigr)<\infty.
\end{equation}
To obtain this bound, apply the exponential martingale and Doob inequalities to positive and negative multiples of the martingale part. Taking $q=2$ yields $\E\int|\vartheta^*|^2<\infty$.

Apply the localized It\^o formula to $\widehat V(X_t^*,Y_t,T-t)$ along the optimal feedback. Completing the square in the Hamiltonian makes the drift zero. The bounds~\eqref{eq:growth} and~\eqref{eq:wealthmoments} dominate its running absolute value by an integrable random variable. Hence
\begin{equation}\label{eq:achieved}
\widehat V(x,y,T)=\E U(X_T^*,Y_T).
\end{equation}

Let $M_t=u(X_t^*,Y_t,T-t)$ and $s_t=s(\ell_t^*,Y_t,T-t)$. Equation~\eqref{eq:hPDE} and It\^o's formula give
\begin{equation}\label{eq:marginaldensity}
\frac{\dd M_t}{M_t}=-\lambda(Y_t)^\top\dd W_t+(D^\top s_t)^\top\dd B_t.
\end{equation}
Indeed, the traded coefficient of $\dd\log M$ is
\[
p\kappa+C^\top s=-k+C^\top s=-\lambda,
\]
the orthogonal coefficient is $D^\top s$, and the drift is $-(|\lambda|^2+|D^\top s|^2)/2$. Applying It\^o's formula to the exponential gives~\eqref{eq:marginaldensity}.

Set $z=M_0$ and $L^*=M/z$. Then $L^*$ has the form~\eqref{eq:density}, with $\nu^*=-D^\top s$. Bounded coefficients make $L^*$ a strictly positive true martingale with all finite positive and negative moments and the required running maximum moments. The product $L^*X^*$ has zero drift and bounded proportional diffusion coefficients $(\kappa-\lambda,D^\top s)$. Consequently,
\begin{equation}\label{eq:budget}
\E[L_T^*X_T^*]=x,
\qquad U_x(X_T^*,Y_T)=zL_T^*.
\end{equation}

\begin{proposition}[Verification and uniqueness in the admissible class]\label{prop:verify}
The function $\widehat V$ equals the value function~\eqref{eq:value}. In the original admissible class, optimal terminal wealth is unique almost surely, the optimal wealth process is unique up to indistinguishability, and the traded exposure is unique with respect to $\dd t\otimes\dd\Pp$.
\end{proposition}
\begin{proof}
For any admissible wealth $X^\vartheta$, the product $L^*X^\vartheta$ is a nonnegative local martingale. Hence
\[
\E[L_T^*X_T^\vartheta]\le x.
\]
The local calculation is first stopped where the density, wealth, and integrated squared exposure are bounded, and the stopping times are then removed. Bounded $\lambda$ and the square-integrability condition make $X_T^\vartheta$ integrable, so the positive part of utility is integrable. The statewise Fenchel inequality gives
\begin{align*}
\E U(X_T^\vartheta,Y_T)
&\le\E\widetilde U(zL_T^*,Y_T)+zx\\
&=\E U(X_T^*,Y_T)=\widehat V(x,y,T).
\end{align*}
The conjugate term is integrable by~\eqref{eq:growth} and the density moment bounds; equality uses~\eqref{eq:budget}. The argument also covers competitors whose utility has infinite negative-part expectation.

Admissible wealth and exposure pairs form a convex set. If two optimal terminal wealths differ with positive probability, strict concavity makes their average yield strictly larger expected utility, a contradiction. For any optimal wealth $X$, its terminal value equals $X_T^*$. Thus the nonnegative supermartingale $L^*X$ has initial and terminal expectations both equal to $x$. It is a true martingale closed by its terminal value, and
\[
L_t^*X_t=\E[L_T^*X_T^*\mid\cF_t]=L_t^*X_t^*.
\]
Positivity of $L^*$ gives equality of the wealth paths. Uniqueness of continuous semimartingale decomposition then gives $\int_0^T|\vartheta_t-\vartheta_t^*|^2\dd t=0$ almost surely.
\end{proof}

\subsection{Dual attainment and uniform control bounds}\label{sec:duality}
The following proposition isolates the duality argument used below.
\begin{proposition}\label{prop:duality}
Suppose $U(1,\cdot)$ is bounded, utility and its conjugate satisfy~\eqref{eq:growth}, the finite value function satisfies $V_x>0$ and $V_{xx}<0$, and, for every fixed $(y,T)$, its marginal maps $(0,\infty)$ onto $(0,\infty)$. For each $(x,y,T)$, assume an admissible optimal wealth $X^*$ with finite expected utility and a density $L^*$ satisfy~\eqref{eq:budget} for some positive multiplier. Assume the density coefficients have a common bound over initial wealth and factor states at each horizon. Then
\begin{equation}\label{eq:conjugacy}
v(z,y,T)=\sup_{x>0}\{V(x,y,T)-zx\},\qquad
V(x,y,T)=\inf_{z>0}\{v(z,y,T)+zx\}.
\end{equation}
For each $z>0$ the optimal density is unique, and for each $x>0$ the minimizing multiplier and its density are unique. Every deterministic bound containing the constructed coefficients gives the same values for all initial states and multipliers.
\end{proposition}
\begin{proof}
Fix $(x,y,T)$ and denote its multiplier in~\eqref{eq:budget} by $\zeta$. For any admissible wealth starting from $x'>0$, the nonnegative local martingale $L^*X$ gives $\E[L_T^*X_T]\le x'$. Fenchel's inequality for $X_T$ and equality for $X_T^*$ give
\begin{equation*}
V(x',y,T)\le \E\widetilde U(\zeta L_T^*,Y_T)+\zeta x'
= V(x,y,T)+\zeta(x'-x).
\end{equation*}
Differentiability in wealth now implies $\zeta=V_x(x,y,T)$. Conversely, given $z>0$, strict monotonicity and surjectivity of the marginal select the unique $x$ with $V_x(x,y,T)=z$. Take its $X^*,L^*$. For every other density $L^\nu$ with bounded coefficients, $L^\nu X^*$ is a nonnegative local martingale, and therefore
\begin{align*}
\E\widetilde U(zL_T^\nu,Y_T)
&\ge\E U(X_T^*,Y_T)-z\E[L_T^\nu X_T^*]\\
&\ge V(x,y,T)-zx.
\end{align*}
The density $L^*$ gives equality in both steps. Strict concavity makes the same $x$ the unique maximizer in the Legendre transform; the outer multiplier $z=V_x(x,y,T)$ also gives equality. This proves conjugacy and attainment.

If another density $L$ attains the same fixed-multiplier value, let its terminal Fenchel gap against $X_T^*$ be
\[
\Delta=\widetilde U(zL_T,Y_T)+zL_TX_T^*-U(X_T^*,Y_T)\ge0.
\]
The budget inequality gives $0\le\E\Delta\le0$. Thus $zL_T=U_x(X_T^*,Y_T)=zL_T^*$. The two true martingales have the same terminal value, so their entire paths and Brownian coefficients agree. If $(z,L)$ is another optimal outer pair, set $z^*=V_x(x,y,T)$. Then
\[
0=\E\Delta+z\{x-\E[L_TX_T^*]\}.
\]
Both terms are nonnegative, giving $zL_T=z^*L_T^*$ and the budget equality. Substitution yields $(z^*/z)x=x$, so $z=z^*$. Finally, a truncation containing the actual optimal coefficient leaves each minimum unchanged.
\end{proof}

The proposition also applies to the enlarged density class $\mathfrak L_T$. This class consists of~\eqref{eq:density} generated by predictable coefficients satisfying $\int_0^T|\nu_t|^2\dd t<\infty$ almost surely. The densities are strictly positive on the entire interval, including the terminal time, and may be strict local martingales. Since
\[
\widetilde U(zL_T,Y_T)\ge U(1,Y_T)-zL_T,
\qquad \E L_T\le1,
\]
the negative part of the conjugate is integrable, and the preceding lower bound remains valid in the extended expectation sense. If such a density attains the value, Fenchel equality forces $L_T=L_T^*$. Its terminal expectation is one, so it is itself a closed true martingale and the same uniqueness proof applies.

The risk-aversion interval makes $\ell\mapsto h(\ell,y,T)$ strictly decreasing and onto $\R$. The smooth construction therefore satisfies the proposition's marginal-surjectivity condition. Formula~\eqref{eq:nustar} completes the portfolio and duality conclusions of Theorems~\ref{thm:regular} and~\ref{thm:scalar}.

A deterministic coefficient bound also implies that $\int\nu^*\dd B$ is BMO, namely
\[
\sup_{\sigma\le T}\left\|\E\left[\int_\sigma^T|\nu_t^*|^2\dd t\,
\middle|\,\cF_\sigma\right]\right\|_\infty<\infty,
\]
where the supremum is over stopping times. The converse fails. The deterministic function $\nu_t=(T-t)^{-1/4}$ is unbounded for $t<T$, while every remaining conditional energy is at most $2\sqrt T$. Exact deterministic truncation uses the essential bound on the coefficient itself.

\subsection{Approximation of state-independent \texorpdfstring{$C^4$}{C4} utility}\label{sec:weak}
\begin{theorem}\label{thm:weak}
Let $\beta,\lambda\in C_b^{4+\alpha}$. Suppose the market satisfies~\eqref{eq:separation}, or a condition of Theorem~\ref{thm:scalar} applicable to $k_0=\lambda$. For every utility satisfying Assumption~\ref{ass:weak}, the $C^4$-utility conclusions of Theorem~\ref{thm:regular} hold. The fixed-horizon condition~\eqref{eq:smallC} is also sufficient on the corresponding horizon.
\end{theorem}
\begin{proof}
Let $\eta_\varepsilon$ be a nonnegative compactly supported mollifier on $\R$, and set $h_0^\varepsilon=h_0*\eta_\varepsilon$. Global Lipschitz continuity gives
\begin{equation}\label{eq:mollification}
-a_+\le(h_0^\varepsilon)'\le-a_-,\qquad
\|h_0^\varepsilon-h_0\|_\infty
\le a_+\varepsilon\int|r|\eta(r)\dd r.
\end{equation}
Define $(U^\varepsilon)'(x)=\exp h_0^\varepsilon(\log x)$ and $U^\varepsilon(1)=U(1)$. Each mollified utility satisfies the smooth assumptions. The preceding classical construction and verification give its actual solutions $h^\varepsilon,V^\varepsilon$.

By~\eqref{eq:contraction},
\[
\sup_{0\le\tau\le T}\|h^\varepsilon(\tau)-h^\delta(\tau)\|_\infty
\le\|h_0^\varepsilon-h_0^\delta\|_\infty.
\]
After subtracting any fixed member, the family is therefore uniformly Cauchy on the whole space-time strip. The gradient estimate is uniform in the mollification parameter, and the initial factor gradient is zero. Lemma~\ref{lem:timemodulus} gives a uniform time modulus. The limit has the original initial trace and satisfies
\begin{equation}\label{eq:weaktrace}
\sup_{\ell,y}|h(\ell,y,\tau)-h_0(\ell)|
\le A_T(\sqrt\tau+\tau).
\end{equation}

The market conditions give a positive lower bound on $|k^\varepsilon|$ uniform in $\varepsilon$. On a positive remaining-time strip, Lemma~\ref{lem:holder} applied to the divergence equations~\eqref{eq:divgradient} first gives a common parabolic H\"older bound on $\nabla h^\varepsilon$. We then apply~\eqref{eq:schauder} to the nondivergence equation~\eqref{eq:hPDE} and its spatial derivatives. Subtracting the value of $h^\varepsilon$ at the cylinder center gives the local function bound from the common spatial Lipschitz bound and time modulus. These estimates control the required derivatives on positive-time compact sets independently of the higher derivatives of $h_0^\varepsilon$. A diagonal subsequence converges there together with its derivatives, and the uniform limit identifies its function component as $h$. Thus $h$ solves the marginal equation classically at positive times.

The source in the recovery equation~\eqref{eq:integrationconstant} is bounded on every finite horizon and has local parabolic regularity at positive times. Its semigroup integral defines $a$, with $a\to U(1)$ at time zero. Formula~\eqref{eq:recover} gives a classical candidate value and the HJB equation, with locally uniform terminal trace $U$. Estimate~\eqref{eq:weaktrace} and the risk-aversion bounds give the uniform wealth-growth bounds needed for verification.

The feedback coefficients are locally Lipschitz on every $[0,T-\delta]$ and bounded on $[0,T)$. The local strong solutions agree on overlaps. Bounded drift and quadratic variation give a finite continuous terminal limit for log-wealth, with all the moments in~\eqref{eq:wealthmoments}. Perform classical verification and the marginal-density It\^o calculation up to $T-\delta$, then let $\delta\downarrow0$. Estimate~\eqref{eq:weaktrace} and the wealth moments identify the terminal marginal $U'(X_T^*)$, while bounded density coefficients give true martingales. The arguments of Propositions~\ref{prop:verify} and~\ref{prop:duality} apply, yielding admissibility, optimality, uniqueness, and all dual conclusions.
\end{proof}

\subsection{Legendre geometry}
Let $x=x(q,y,\tau)$ be the unique solution of $V_x=e^q$, and define
\[
\Wcal(q,y,\tau)=V(x(q,y,\tau),y,\tau)-e^q x(q,y,\tau).
\]
Envelope and implicit differentiation give
\begin{gather}\label{eq:legendre}
P=-\Wcal_q=e^qx,\qquad
Q=\Wcal_{qq}-\Wcal_q=-\frac{e^{2q}}{V_{xx}}>0,\notag\\
H=Q/P=-1/p,\qquad
G=\nabla_y\Wcal_q/Q=-s,\qquad k=\lambda-C^\top G.
\end{gather}
All primal and dual quantities are evaluated at corresponding states. If $P_0=e^q I(e^q,y)$ and $Q_0=H_0P_0$ are the terminal quantities, and $\|h-h_0\|_\infty\le A_T$, then
\begin{equation}\label{eq:relativecurvature}
e^{-A_T/a_-}\le\frac P{P_0}\le e^{A_T/a_-},\qquad
\frac{a_-}{a_+}e^{-A_T/a_-}\le\frac Q{Q_0}
\le\frac{a_+}{a_-}e^{A_T/a_-}.
\end{equation}
Indeed, the marginal equations $h(\ell,y,\tau)=q$ and $h_0(\ell_0,y)=q$, together with $|h_{0\ell}|\ge a_-$, imply $|\ell-\ell_0|\le A_T/a_-$. Combine this with $P=e^qe^\ell$ and $H\in[1/a_+,1/a_-]$.

The dual equation is
\begin{equation}\label{eq:dualPDE}
\Wcal_\tau=\tfrac12\Delta_y\Wcal+\beta\cdot\nabla_y\Wcal
+\tfrac12|\lambda|^2Q-(C\lambda)\cdot\nabla_y\Wcal_q
-\frac{(\nabla_y\Wcal_q)^\top R\nabla_y\Wcal_q}{2Q}.
\end{equation}
Its second-order linearization has matrix
\[
\mathsf A^{\rm d}=\frac12
\begin{pmatrix}|\lambda|^2+G^\top RG&-(C\lambda+RG)^\top\\
-(C\lambda+RG)&I_d\end{pmatrix},
\quad
\det\mathsf A^{\rm d}=\frac{k^\top(I_n-C^\top C)k}{2^{d+1}}.
\]
At a state with the required classical derivatives, degeneracy of this principal matrix is therefore equivalent to vanishing of the entire optimal traded exposure. The uniform lower bound in~\eqref{eq:relativecurvature} concerns normalized curvature; unnormalized $Q$ is strictly positive pointwise.

\section{Finite-order degeneracy and strong optimal portfolios}\label{sec:finite}
\subsection{Commutator rescaling and uniform local estimates}
This section proves Theorem~\ref{thm:finite}. In coordinates $(\ell,y)\in\R^2$, define
\[
X_0=\lambda(y)\partial_\ell,\qquad Y=\partial_y.
\]
The nonzero iterated commutators are, up to sign,
\begin{equation}\label{eq:brackets}
\operatorname{ad}_Y^jX_0=\lambda^{(j)}(y)\partial_\ell.
\end{equation}
Condition~\eqref{eq:finitetype} therefore gives H\"ormander's spanning condition of step at most $m+1$. For $0<\varepsilon\le1$, set
\begin{equation}\label{eq:fields}
v_j^\varepsilon(y)=\varepsilon^j\lambda^{(j)}(y),\qquad
X_j^\varepsilon=v_j^\varepsilon\partial_\ell\quad(0\le j\le m),\qquad Y=\partial_y.
\end{equation}
All these vector fields have zero Euclidean divergence. Write $Z^\varepsilon=(X_0^\varepsilon,\ldots,X_m^\varepsilon,Y)$ and let $d_\varepsilon$ be their control distance. An absolutely continuous curve with controls $a_i$ has velocity and length
\[
\dot\gamma=\sum_i a_iZ_i^\varepsilon(\gamma),\qquad
\int\Bigl(\sum_i|a_i|^2\Bigr)^{1/2}\dd t,
\]
respectively. The distance is the infimum of these lengths over curves joining the two prescribed points. The distance $d_0$ is generated by $X_0,Y$.

\begin{lemma}[A parameter-uniform local modulus]\label{lem:subelliptic}
On a fixed compact spatial neighborhood, let $w^\varepsilon$ be bounded local-energy weak solutions of
\begin{equation}\label{eq:horizontalweak}
\partial_t w^\varepsilon-
\sum_{i,j}Z_i^\varepsilon(a_{ij}^\varepsilon Z_j^\varepsilon w^\varepsilon)
=\sum_i b_i^\varepsilon Z_i^\varepsilon w^\varepsilon
+\sum_i Z_i^\varepsilon J_i^\varepsilon+f^\varepsilon.
\end{equation}
The local energy condition requires $w^\varepsilon$ and its indicated horizontal derivatives to be square-integrable on compact cylinders. Suppose $a^\varepsilon$ is uniformly bounded and uniformly positive definite in the vector-field index space, and $b^\varepsilon,J^\varepsilon,f^\varepsilon,w^\varepsilon$ have bounds independent of $\varepsilon$. On smaller compact cylinders separated from the initial time, each $w^\varepsilon$ admits a continuous representative satisfying, for common constants $A<\infty$ and $\gamma\in(0,1)$,
\begin{equation}\label{eq:intrinsic}
|w^\varepsilon(z,t)-w^\varepsilon(z',t')|
\le A\bigl(d_\varepsilon(z,z')+|t-t'|^{1/2}\bigr)^\gamma.
\end{equation}
The family is locally equicontinuous in the ordinary topology. At fixed $\ell$, the distance on the right can be replaced by $|y-y'|+|t-t'|^{1/2}$.
\end{lemma}
\begin{proof}
Fix compact neighborhoods $K_0\Subset K'\Subset K_1$ and a positive distance from the initial time. Write
\[
\delta_m^2=\inf_y\sum_{j=0}^m|\lambda^{(j)}(y)|^2>0.
\]
At every point of $K_1$, one of the determinants formed by $Y$ and $\operatorname{ad}_Y^jX_0$ has magnitude at least $\delta_m/\sqrt{m+1}$. The required finite-order coefficient norms are bounded on a neighborhood of $K_1$. The scaling in~\eqref{eq:fields} is the commutator scaling of \textcite[Section~4]{CCR13}. Their Propositions~4.4 and~4.6 supply constants $C_D,C_P$ and a radius $r_0>0$, independent of $\varepsilon$, such that
\begin{align}\label{eq:uniformgeometry}
 |B_\varepsilon(z,2r)|&\le C_D|B_\varepsilon(z,r)|,\notag\\
 \int_{B_\varepsilon(z,r)}|f-f_{B_\varepsilon(z,r)}|^2
 &\le C_Pr^2\int_{B_\varepsilon(z,2r)}|Z^\varepsilon f|^2,
\end{align}
for $z\in K'$ and $0<r<r_0$. Here balls and averages use $d_\varepsilon$ and Lebesgue measure. Redundant signed copies in the commutator list change the control norm by a factor bounded in terms of $m$. These estimates therefore hold for the displayed fields. Uniform bounds on their Euclidean speeds allow us to take $r_0\le1$ small enough that $B_\varepsilon(z,r_0)\subset K'$ for $z\in K_0$ and $B_\varepsilon(z',2r_0)\subset K_1$ for $z'\in K'$. We use a common doubling dimension larger than two.

For $\varepsilon>0$, the control distance satisfies $|Z^\varepsilon d_\varepsilon(\cdot,z_0)|\le1$ almost everywhere in the horizontal dual norm. Metric cutoffs therefore have uniform horizontal derivative bounds. The divergence flux $a^\varepsilon\xi+J^\varepsilon$ in the weak equation satisfies
\[
\xi\cdot(a^\varepsilon\xi+J^\varepsilon)
\ge\tfrac\kappa2|\xi|^2-\frac{|J^\varepsilon|^2}{2\kappa},
\qquad
|a^\varepsilon\xi+J^\varepsilon|\le\Lambda|\xi|+|J^\varepsilon|.
\]
The nondiffergence term is bounded by $|b^\varepsilon||\xi|+|f^\varepsilon|$. All structural functions in \textcite[(3.2)]{CCR13} can therefore be chosen bounded. Fixed mixed-integrability exponents satisfying their strict inequalities can be selected for the common doubling dimension. These choices are independent of $\varepsilon$.

There is also a uniform local energy bound. Let $\eta$ be a space-time cutoff, compactly supported in space and vanishing at the lower time boundary. Testing~\eqref{eq:horizontalweak} with $w^\varepsilon\eta^2$ and using Young's inequality gives
\begin{align}\label{eq:horizontalenergy}
 &\sup_t\int |w^\varepsilon|^2\eta^2
   +\iint\eta^2|Z^\varepsilon w^\varepsilon|^2\notag\\
 &\qquad\le C\iint |w^\varepsilon|^2
 (|\eta\eta_t|+|Z^\varepsilon\eta|^2+|b^\varepsilon|^2\eta^2)
 +C\iint (|J^\varepsilon|^2+|f^\varepsilon|\,|w^\varepsilon|)\eta^2.
\end{align}
The integrals are over the cutoff cylinder, and the supremum is over its time interval. The constant depends on the lower and upper ellipticity bounds in the field indices. Steklov averages justify this test for local-energy weak solutions.

Write $Q_r=B_\varepsilon(z,r)\times(t_0-r^2,t_0)$ with $z\in K_0$, $0<r<r_0$, and $Q_r$ contained in the given cylinder. Set $s=(t-t_0)/r^2$, $\widehat Z=rZ^\varepsilon$, and $\dd\mu=\dd z'/|B_\varepsilon(z,r)|$. The rescaled distance is $d_\varepsilon/r$. Doubling, Poincar\'e, and the horizontal cutoff bounds retain their constants. For $z'\in B_\varepsilon(z,r)$, the inclusion $B_\varepsilon(z,r)\subset B_\varepsilon(z',2r)$ and four doublings give $\mu(B_\varepsilon(z',r/8))\ge C_D^{-4}$. This controls the lower reference volume in the weighted Poincar\'e inequality. In the rescaled equation the principal coefficients are $a^\varepsilon$, the drift is $r b^\varepsilon$, and the vector and scalar sources are $rJ^\varepsilon$ and $r^2f^\varepsilon$. Equivalently, the linear coordinate $u=(z'-z)/|B_\varepsilon(z,r)|^{1/2}$ on $\R^2$ gives $\dd u=\dd\mu$ and transports the rescaled fields and weak equation to Lebesgue measure. The mixed norms on this cylinder of unit measure and unit time length are bounded by the corresponding suprema.

Let $m_r,M_r$ be the essential infimum and supremum of $w^\varepsilon$ on $Q_r$. Apply \textcite[Theorem~1.2]{CCR13} to $w^\varepsilon-m_r$ and $M_r-w^\varepsilon$ at rescaled radius $1/8$ with top time $s=0$. In the original variables the later cylinder is $Q_{r/8}$ and the earlier one is
\[
Q^-=B_\varepsilon(z,r/8)\times(t_0-8r^2/64,t_0-7r^2/64).
\]
The containing cylinder $Q_{3r/8}$ lies in $Q_r$. Write $\omega_r=M_r-m_r$. Adding the two Harnack inequalities yields, with $H>1$ and $A_1<\infty$ independent of $r,\varepsilon$,
\[
\omega_r+\operatorname*{ess\,osc}_{Q^-}w^\varepsilon
\le H(\omega_r-\omega_{r/8})
+A_1\bigl(r\|J^\varepsilon\|_\infty+r^2\|f^\varepsilon\|_\infty\bigr).
\]
Thus $\omega_{r/8}\le(1-H^{-1})\omega_r+A_2r$ for a common $A_2$. Iteration gives $\omega_\rho\le A_3\rho^\gamma$ on smaller compact cylinders for any $0<\gamma<\min\{1,-\log(1-H^{-1})/\log 8\}$. At Lebesgue points this yields~\eqref{eq:intrinsic}, and continuous extension gives the stated representative. All cylinders end at or before $t_0$, so the same estimate gives its one-sided extension to the upper time face.

Adding the rescaled fields can only shorten distance, so $d_\varepsilon\le d_0$. The local ball-box estimate for the fixed-step system gives
\[
d_0(z,z')\le A|z-z'|^{1/(m+1)},
\]
for nearby points, with constants determined by finite-order coefficient bounds and the spanning margin on the compact neighborhood. At fixed $\ell$, direct motion along $Y$ gives
$d_0((\ell,y),(\ell,y'))\le|y-y'|$. These inequalities prove both continuity conclusions.
\end{proof}

\subsection{Auxiliary markets and their gradient equations}
Take $m+1$ traded Brownian motions $W^0,\ldots,W^m$, independent of the factor Brownian motion $B$, with risk-price vector
\begin{equation}\label{eq:auxprice}
v^\varepsilon=(\lambda,\varepsilon\lambda',\ldots,\varepsilon^m\lambda^{(m)}),
\qquad \Lambda_\varepsilon^2=\sum_{j=0}^m(v_j^\varepsilon)^2.
\end{equation}
For every $\varepsilon>0$, $\inf\Lambda_\varepsilon>0$. Theorem~\ref{thm:weak} therefore gives the value function and strong optimal portfolio for this orthogonal auxiliary market. Denote its marginal quantities by $h^\varepsilon,p^\varepsilon,s^\varepsilon$. Since
\[
\sup_{\varepsilon\le1}\|v^\varepsilon\|_\infty<\infty,
\qquad
\sup_{\varepsilon\le1}\|(v^\varepsilon)'\|_\infty<\infty,
\]
the gradient bounds are uniform in $\varepsilon$. As $\varepsilon\downarrow0$, $\|v^\varepsilon\|_\infty\to\|\lambda\|_\infty$ and $\|(v^\varepsilon)'\|_\infty\to\|\lambda'\|_\infty$.

Put $a(p)=1/(2p^2)$ and define
\begin{align}\label{eq:horizontaloperator}
\mathscr P_\varepsilon w={}&w_\tau-
\sum_{j=0}^mX_j^\varepsilon(a(p^\varepsilon)X_j^\varepsilon w)
-\tfrac12Y^2w\notag\\
&-\sum_{j=0}^m\frac{v_j^\varepsilon}{2(p^\varepsilon)^2}X_j^\varepsilon w
-(\beta+s^\varepsilon)Yw.
\end{align}
The gradients satisfy
\begin{equation}\label{eq:horizontalgradients}
\begin{split}
\mathscr P_\varepsilon p^\varepsilon&=0,\\
\mathscr P_\varepsilon s^\varepsilon&=
\sum_{j=0}^mX_j^\varepsilon\left(-\frac{(v_j^\varepsilon)'}{p^\varepsilon}\right)
+\beta's^\varepsilon
-\sum_{j=0}^mv_j^\varepsilon(v_j^\varepsilon)'
\left(1+\frac1{p^\varepsilon}\right).
\end{split}
\end{equation}
To verify these identities, write the auxiliary marginal equation as
\[
h_\tau^\varepsilon=
\partial_\ell\left(-\frac{\Lambda_\varepsilon^2}{2p^\varepsilon}\right)
+\tfrac12h_{yy}^\varepsilon
+\beta s^\varepsilon+\tfrac12(s^\varepsilon)^2
-\tfrac12\Lambda_\varepsilon^2(1+(p^\varepsilon)^{-1}).
\]
Differentiate in $\ell$ and $y$, using $p_y^\varepsilon=s_\ell^\varepsilon$ and
$\partial_y\Lambda_\varepsilon^2=2\sum_jv_j^\varepsilon(v_j^\varepsilon)'$.
Differentiation of the source through the gradients gives the horizontal drifts in~\eqref{eq:horizontaloperator}. Explicit differentiation of the flux gives the horizontal divergence in~\eqref{eq:horizontalgradients}. The calculation divides only by $p^\varepsilon$, never by a risk-price component.

The principal matrix in the vector-field indices is diagonal, with its first $m+1$ entries equal to $a(p^\varepsilon)$ and its last entry equal to $1/2$. The risk-aversion interval makes it uniformly positive definite. The drifts, vector sources, and scalar sources have bounds independent of $\varepsilon$. Each approximation is classical at positive times and satisfies the local energy requirement; estimate~\eqref{eq:horizontalenergy} bounds that energy uniformly on smaller cylinders. Lemma~\ref{lem:subelliptic} gives a uniform H\"older modulus for $p^\varepsilon,s^\varepsilon$ on positive-time compact sets. Lemma~\ref{lem:timemodulus} also applies to $h^\varepsilon$. A diagonal subsequence therefore satisfies
\begin{equation}\label{eq:compactness}
h^\varepsilon\to h,\qquad
p^\varepsilon\to p,\qquad s^\varepsilon\to s,
\end{equation}
locally uniformly on positive-time compact sets. Integration along spatial line segments gives $p=h_\ell$ and $s=h_y$. Local uniform convergence of the bounded fluxes and sources passes the marginal equation to the limit in distributional form and gives
\begin{equation}\label{eq:finitetrace}
\sup_{\ell,y}|h(\ell,y,\tau)-h_0(\ell)|
\le A_T(\sqrt\tau+\tau).
\end{equation}
Passing to the limit in the auxiliary gradient bounds, and using convergence of the coefficient norms, yields the precise bound $K(T)$ for the original risk price.

\subsection{Recovery of ordinary classical derivatives from the factor equation}
The preceding compactness gives ordinary first derivatives of $h$. Second factor derivatives of the value are obtained from a separate equation. For fixed $x>0$, the auxiliary value satisfies
\begin{equation}\label{eq:factorvalue}
V_\tau^\varepsilon-\tfrac12V_{yy}^\varepsilon-\beta V_y^\varepsilon
=q^\varepsilon(x,y,\tau),\qquad V^\varepsilon(x,y,0)=U(x),
\end{equation}
where
\begin{equation}\label{eq:valuesource}
q^\varepsilon(x,y,\tau)
=-\frac{\Lambda_\varepsilon(y)^2x
 e^{h^\varepsilon(\log x,y,\tau)}}{2p^\varepsilon(\log x,y,\tau)}.
\end{equation}
For each finite $T$ and compact wealth interval, the source is bounded uniformly over $y\in\R$, $0\le\tau\le T$, and $0<\varepsilon\le1$. This follows from the risk-aversion interval, uniform time modulus, and boundedness of $h_0$ on that wealth interval.

Let $P_t$ be the factor semigroup. The Feynman--Kac formula gives
\begin{equation}\label{eq:factorrepresentation}
V^\varepsilon(x,y,\tau)=U(x)+
\int_0^\tau P_{\tau-r}q^\varepsilon(x,\cdot,r)(y)\dd r.
\end{equation}
The sources converge locally uniformly to
\[
q(x,y,\tau)=-\lambda(y)^2x e^{h(\log x,y,\tau)}/(2p(\log x,y,\tau)).
\]
For initial wealth and factor states in compact sets, the contribution of $r\in[0,\delta]$ is at most $C_T\delta$. On $[\delta,T]$, first restrict the factor path to a large compact set and use local uniform convergence of the source there. The complementary contribution is bounded by a constant times the exit probability of the factor, which tends to zero uniformly over the compact set of initial states. Indeed, $Y_t=y+B_t+\int_0^t\beta(Y_u)\dd u$ and $\beta$ is bounded. Letting $\varepsilon\downarrow0$, then enlarging the compact set and taking $\delta\downarrow0$, proves local uniform convergence of~\eqref{eq:factorrepresentation}. Its limit defines $V$.

Fix a compact wealth interval $I\Subset(0,\infty)$ and nested factor cylinders $Q_r\Subset Q_{2r}$ at positive remaining times. At each fixed $\ell$, the direct $Y$ path in Lemma~\ref{lem:subelliptic} gives
\[
\sup_{0<\varepsilon\le1,\,x\in I}
\|q^\varepsilon(x,\cdot,\cdot)\|_{C^{\gamma,\gamma/2}(Q_{2r})}<\infty.
\]
Local uniform convergence, combined with H\"older interpolation, gives convergence of the sources in every smaller exponent $\eta\in(0,\gamma)$. For example,
\[
\|q^\varepsilon-q^{\varepsilon'}\|_{C^{\eta,\eta/2}}
\le C\|q^\varepsilon-q^{\varepsilon'}\|_\infty^{1-\eta/\gamma},
\]
on the fixed cylinder, uniformly in $x\in I$. The factor Schauder estimate applied to the difference of~\eqref{eq:factorvalue} then gives
\begin{align}\label{eq:parameterSchauder}
 &\|V^\varepsilon(x)-V^{\varepsilon'}(x)\|_{C^{2+\eta,1+\eta/2}(Q_r)}\notag\\
 &\qquad\le C\bigl(
 \|V^\varepsilon(x)-V^{\varepsilon'}(x)\|_{L^\infty(Q_{2r})}
 +\|q^\varepsilon(x)-q^{\varepsilon'}(x)\|_{C^{\eta,\eta/2}(Q_{2r})}\bigr).
\end{align}
Both terms tend to zero uniformly on $I$. To check the wealth parameter, apply the same estimate to $V^\varepsilon(x_j,\cdot,\cdot)-V^\varepsilon(x,\cdot,\cdot)$ for $x_j\to x$. Joint local equicontinuity of the sources gives uniform convergence of their differences, and interpolation gives convergence in each smaller H\"older exponent. The value differences are uniformly small because $V_x^\varepsilon=e^{h^\varepsilon}$ is uniformly bounded on compact wealth intervals. Passing to the limit proves joint continuity of $V_y,V_{yy},V_\tau$.

Wealth derivatives follow from the marginal integral identity. For example, pass to the limit in
\[
V^\varepsilon(x_2,y,\tau)-V^\varepsilon(x_1,y,\tau)
=\int_{x_1}^{x_2}e^{h^\varepsilon(\log r,y,\tau)}\dd r
\]
and then differentiate to obtain
\begin{equation}\label{eq:finitepartials}
V_x=e^h,\qquad V_{xx}=e^hp/x<0,\qquad V_{xy}=e^hs.
\end{equation}
Together with the factor equation, this proves the classical HJB equation
\begin{equation}\label{eq:orthogonalHJB}
V_\tau=\tfrac12V_{yy}+\beta V_y-\frac{\lambda^2V_x^2}{2V_{xx}}.
\end{equation}
All marginal quantities here are evaluated at $\ell=\log x$.

Zero exposure in each auxiliary market gives $V^\varepsilon\ge U(x)$, hence $V\ge U(x)$. The uniform marginal bounds and the representation at $x=1$ give, for all $y$ and $\tau\le T$,
\begin{equation}\label{eq:degrowth}
|V(x,y,\tau)|\le A_T(1+x^N+x^{-N}),\qquad
V^+(x,y,\tau)\le A_T(1+x).
\end{equation}
The second bound also follows from concavity and the uniform bounds on $V(1,y,\tau)$ and $V_x(1,y,\tau)$. Formula~\eqref{eq:factorrepresentation} gives the locally uniform terminal trace $U$.

\subsection{Pathwise uniqueness from optimality}
\begin{lemma}\label{lem:weakstrong}
In the orthogonal market with bounded $\lambda$ and bounded globally Lipschitz $\beta$, let $v$ solve~\eqref{eq:orthogonalHJB} classically at positive remaining times, have locally uniform terminal trace $U$, and satisfy $v_x>0$, $v_{xx}<0$, $v\ge U(x)$, and~\eqref{eq:degrowth}. Suppose its maximizing proportional exposure
\[
\kappa=-\lambda v_x/(xv_{xx})
\]
is bounded on each finite horizon and continuous at positive remaining times, and the feedback system has a weak solution. Set the feedback to zero at calendar time $T$. Each weak feedback solution attains $v$ among all controls satisfying~\eqref{eq:admissible} on its own filtered probability space, where $(W,B)$ is Brownian in the given filtration. The feedback system is pathwise unique and has a strong solution on the original Brownian probability space.
\end{lemma}
\begin{proof}
Every weak feedback solution has bounded logarithmic drift and diffusion, hence all finite positive and negative running wealth moments. Apply It\^o's formula to $v(X_t,Y_t,T-t)$ before the terminal time. The maximizing feedback gives zero drift. The growth bound dominates its running absolute value by an integrable function of the positive and negative running wealth powers. It is a uniformly integrable martingale. Continuity of the state path and the local uniform terminal trace identify its terminal value as $U(X_T)$, so its expectation is $v(x,y,T)$.

For an arbitrary admissible competitor, fix a cash shift $a>0$. The wealth $X+a$ starts from $x+a$ and is self-financing under the same exposure. The HJB inequality makes $v(X_t+a,Y_t,T-t)$ a local supermartingale bounded below by $U(a)$. Localization and Fatou's lemma at the terminal time give
\[
\E U(X_T+a)\le v(x+a,y,T).
\]
Since $U(X_T)\le U(X_T+a)$ and the positive part is integrable, letting $a\downarrow0$ gives $\E U(X_T)\le v(x,y,T)$. This argument applies to any filtration in which the driving coordinates remain Brownian motions.

Consider any two feedback solutions with the same initial state and the same Brownian drivers on a common filtered probability space. The factor equation is Lipschitz, so the factor paths agree. Both wealth processes are admissible and optimal on this filtration, and their average is admissible. Strict concavity forces equality of their terminal wealths. Let the minimal martingale density be
\[
Z=\cE\left(-\int\lambda(Y_t)\dd W_t\right).
\]
For either feedback wealth, $ZX$ has bounded proportional diffusion coefficient $\kappa-\lambda$ and is a true martingale. Hence
\[
Z_tX_t^1=\E[Z_TX_T^1\mid\cF_t]
=\E[Z_TX_T^2\mid\cF_t]=Z_tX_t^2.
\]
Positivity of $Z$ gives equality of the wealth paths, proving pathwise uniqueness. Weak existence and pathwise uniqueness yield strong existence on the given probability space by the Yamada--Watanabe theorem \cite{YW71}. Any other optimal strategy has the same terminal wealth. Its nonnegative supermartingale $ZX$ has equal initial and terminal expectations, so the terminal value likewise determines its entire wealth path and exposure.
\end{proof}

\subsection{Weak limits of auxiliary controls and dual densities}
For the strong auxiliary-market optimizers, the proportional exposures and orthogonal density coefficients are
\[
\kappa_j^\varepsilon=-v_j^\varepsilon/p^\varepsilon,
\qquad \nu^\varepsilon=-s^\varepsilon.
\]
They are uniformly bounded in $\varepsilon$ and the initial state. Consider jointly optimal log-wealth, the factor, the logarithm of the normalized marginal density, and all driving Brownian coordinates. This joint process has bounded drift and diffusion. The Burkholder--Davis--Gundy inequality gives fourth-moment increment bounds of order $|t-s|^2$, hence tightness of the continuous-path laws.

Let $\Xi^\varepsilon$ collect these coordinates, and write $\mathcal G_t^\varepsilon$ for their joint generator. For each $\phi\in C_c^\infty$, the process
\[
\phi(\Xi_t^\varepsilon)-\phi(\Xi_0^\varepsilon)
-\int_0^t\mathcal G_u^\varepsilon\phi(\Xi_u^\varepsilon)\dd u
\]
is a martingale. On $[0,T-\delta]$, the generators converge locally uniformly by~\eqref{eq:compactness}. Their bounded coefficients and tightness control excursions outside compact sets; the integral over the last interval of length $\delta$ is bounded by $C_\phi\delta$. Testing against bounded continuous functions of finitely many earlier coordinates and passing to the limit preserves the martingale identities. Localized linear and quadratic tests preserve all cross-variations. In particular, the retained driving coordinates are continuous martingales with covariance matrix $tI$. L\'evy's characterization makes them a vector Brownian motion in the joint limiting filtration. Its coordinates are independent. The limit satisfies
\begin{align}\label{eq:limitSDE}
\dd\ell_t&=(\kappa\lambda-\kappa^2/2)\dd t+\kappa\dd W_t^0,
&\kappa&=-\lambda/p,\notag\\
\dd Y_t&=\beta(Y_t)\dd t+\dd B_t,
&\frac{\dd L_t}{L_t}&=-\lambda(Y_t)\dd W_t^0+s(\ell_t,Y_t,T-t)\dd B_t.
\end{align}
For $j\ge1$, the auxiliary traded coefficients vanish in the limit. More precisely, the uniform second wealth moment gives
\[
\E\int_0^T|\vartheta_j^\varepsilon|^2\dd t\le C_T\varepsilon^{2j}.
\]
This constructs the weak feedback solution required by Lemma~\ref{lem:weakstrong}. That lemma identifies $V$ as the value of the original market and gives pathwise uniqueness and strong existence on the given probability space. All possible subsequential value limits consequently agree, and the marginal derivatives in~\eqref{eq:finitepartials} are uniquely determined.

The auxiliary normalized marginal identity is
\[
L_t^\varepsilon=
\frac{\exp h^\varepsilon(\ell_t^\varepsilon,Y_t,T-t)}
{\exp h^\varepsilon(\log x,y,T)}.
\]
On $[0,T-\delta]$, local uniform convergence of $h^\varepsilon$ and weak convergence of the joint continuous paths pass this identity to the limit, first at rational times and then by continuity. As $t\uparrow T$, the deterministic estimate~\eqref{eq:finitetrace} gives
\[
|h(\ell_t,Y_t,T-t)-h_0(\ell_t)|
\le A_T\bigl(\sqrt{T-t}+T-t\bigr).
\]
The right-hand side tends to zero. The bounded coefficients of log-wealth give a finite continuous terminal limit. Since $h_0(\ell)=\log U'(e^\ell)$, the terminal identity is
\begin{equation}\label{eq:finitemarginal}
L_t=\frac{\exp h(\ell_t,Y_t,T-t)}z,
\qquad U'(X_T)=zL_T,
\qquad z=\exp h(\log x,y,T).
\end{equation}
This identity is obtained through the joint martingale-law limit. Classical It\^o verification is applied to the constructed $V$. Given the strong feedback state and Brownian coordinates, the linear density equation has a unique solution, so the identity transfers to the given probability space.

The proportional diffusion coefficients of $L$ and $LX$ are bounded. Both are therefore true martingales, and $\E[L_TX_T]=x$. Proposition~\ref{prop:duality} now gives unique attainment in the fixed-multiplier and outer dual problems. Since $-a_+\le h_\ell\le-a_-$, each multiplier selects a unique initial wealth. The bound $|\nu^*|\le K(T)$ is uniform over this choice and gives exact deterministic truncation. This completes the proof of Theorem~\ref{thm:finite}.

\subsection{Examples and the scope of degeneracy}
For example, $\lambda(y)=\tanh y$ satisfies
\[
\lambda^2+(\lambda')^2=\tanh^2y+\sech^4y\ge\tfrac34,
\]
whereas $\lambda(y)=\sin y$ makes the same sum identically one. For any fixed positive integer $r$, the first nonzero derivative of $(\tanh y)^r$ and $(\sin y)^r$ at a zero has order $r$. Their behavior at infinity or periodicity then verifies~\eqref{eq:finitetype}.

For an orthogonal factor satisfying $\dd Y=b(Y)\dd t+a_F(Y)\dd B$ with $a_F\in C^6(\R)$ and $0<a_0\le a_F\le a_1<\infty$, set
\[
\Phi(y)=\int_0^y a_F(v)^{-1}\dd v,\quad
\bar\beta=(b/a_F-a_F'/2)\circ\Phi^{-1},\quad
\bar\lambda=\lambda\circ\Phi^{-1}.
\]
If the normalized coefficients belong to $C_b^\infty$ and
\begin{equation}\label{eq:intrinsicfinite}
\inf_y\sum_{j=0}^m|(a_F\partial_y)^j\lambda(y)|^2>0,
\end{equation}
then $\partial_z=a_F(y)\partial_y$ for $z=\Phi(y)$, so~\eqref{eq:intrinsicfinite} gives the finite-order hypothesis in the normalized coordinate. Composing the normalized value with $\Phi$ yields the classical value in the original coordinate, with $p^2+a_F^2|\partial_y\log V_x|^2\le K(T)^2$ and $\nu^*=-a_F\partial_y\log V_x$. Here $K(T)$ uses the normalized coefficients. Appendix~\ref{app:extensions} verifies preservation of admissibility.

The finite-order condition is uniform. Infinitely flat zeros, an open interval on which the risk price vanishes, simultaneous decay at infinity of all the indicated derivatives, and endogenous zero-participation sets in general correlated markets lie outside its hypotheses. Appendix~\ref{app:clock} gives another class of factor degeneracies with an exact regularity classification.

\section{Wealth-dependent hedging and dual information}\label{sec:economics}
\subsection{The exact dual value under factor information}
Consider one traded risk and one orthogonal factor, $\dd Y=\beta(Y)\dd t+\dd B$. Assume $\beta,\lambda\in C_b^{4+\alpha}$, $0<\lambda_0\le\lambda\le M$, and $\lambda$ is nonconstant. Terminal utility is state-independent, with conjugate
\begin{equation}\label{eq:finitepowers}
\widetilde U(z)=\sum_{j=1}^Jc_jz^{-r_j},\qquad c_j>0,\quad r_j>0,
\end{equation}
where at least two exponents are distinct and repeated exponents have been combined. This utility satisfies the smooth-preference assumptions; see Appendix~\ref{app:preferences}.

Set
\[
Z_t=\cE\left(-\int_0^t\lambda(Y_u)\dd W_u\right),\qquad
N_t^\nu=\cE\left(-\int_0^t\nu_u\dd B_u\right),\qquad
A_t=\int_0^t\lambda(Y_u)^2\dd u.
\]
The factorization $L^\nu=ZN^\nu$ holds even when $\nu$ uses the full filtration. Let $\cF_t^B$ denote the factor Brownian filtration and define
\begin{equation}\label{eq:restricteddual}
\mathcal D_B(x,y,T)=
\inf_{z>0,\ \nu\text{ bounded and }\cF^B\text{-predictable}}
\{\E\widetilde U(zZ_TN_T^\nu)+zx\}.
\end{equation}
This quantity restricts the information available to the dual coefficient.

Set $\kappa_r=r(r+1)/2$. For $A\ge0$, define
\begin{equation}\label{eq:clockfinite}
\mathfrak F(x,A)=\min_{z>0}
\left\{\sum_jc_je^{\kappa_{r_j}A}z^{-r_j}+xz\right\}.
\end{equation}
The objective is strictly convex and tends to infinity at both endpoints. Its unique minimizer $\zeta_x(A)$ satisfies
\begin{equation}\label{eq:clockbudgetfinite}
x=\sum_jr_jc_je^{\kappa_{r_j}A}\zeta_x(A)^{-r_j-1}.
\end{equation}
The implicit function theorem gives smoothness, positive lower and upper bounds, and bounded derivatives on compact $A$ intervals.

\begin{proposition}\label{prop:restricted}
The restricted dual problem is attained by a bounded factor-predictable coefficient, and
\[
\mathcal D_B(x,y,T)=\E_y\mathfrak F(x,A_T).
\]
\end{proposition}
\begin{proof}
For a factor-predictable coefficient, condition on the entire $B$ path. The terminal factor density $N_T^\nu$ is then known and the traded integral is Gaussian, so
\[
\E[Z_T^{-r}\mid\cF_T^B]=e^{\kappa_rA_T}.
\]
Using $\E N_T^\nu=1$, the restricted objective equals
\[
\E\left[\sum_jc_je^{\kappa_{r_j}A_T}(zN_T^\nu)^{-r_j}+xzN_T^\nu\right]
\ge\E\mathfrak F(x,A_T).
\]
Set $z_B=\E\zeta_x(A_T)$ and prescribe terminal factor density $N_T=\zeta_x(A_T)/z_B$. It has deterministic positive lower and upper bounds and expectation one.

Let $Y^v$ be the factor started at $v$ and define
\[
H(t,a,v)=\frac1{z_B}\E\zeta_x\left(a+
\int_0^{T-t}\lambda(Y_u^v)^2\dd u\right).
\]
For $0\le a\le M^2t$, the argument of $\zeta_x$ lies in $[0,M^2T]$, so $H$ has a uniform positive lower bound. The initial-state derivative of the factor is $J_u=\exp(\int_0^u\beta'(Y_r^v)\dd r)$. Hence
\[
|H_v|\le
\frac{Te^{\|\beta'\|_\infty T}\|(\lambda^2)'\|_\infty}{z_B}
\sup_{0\le a\le M^2T}|\zeta_x'(a)|.
\]
Differentiating under the expectation and using the backward equation justify It\^o's formula for $N_t=H(t,A_t,Y_t)$, giving $\dd N_t=H_v(t,A_t,Y_t)\dd B_t$. Thus $\nu_t=-H_v/H$ is bounded and factor-predictable, realizes the prescribed terminal density, and attains the pointwise minimum in~\eqref{eq:clockfinite}.
\end{proof}

\subsection{Strict improvement with the full filtration}
\begin{theorem}\label{thm:information}
For every $x>0$, $y\in\R$, and $T>0$,
\begin{equation}\label{eq:information}
V(x,y,T)=\mathcal D(x,y,T)
<\mathcal D_B(x,y,T)=\E_y\mathfrak F(x,A_T).
\end{equation}
The unique bounded optimal dual coefficient is not factor-predictable. In particular, it cannot be a deterministic function of time and the current factor alone.
\end{theorem}
\begin{proof}
Suppose a bounded factor-predictable coefficient $\nu$ is locally optimal, at a fixed multiplier $z>0$, against every bounded predictable perturbation on the full filtration. For such a perturbation $a$, put
\[
J_a=\int_0^Ta_t\dd B_t+\int_0^Ta_t\nu_t\dd t.
\]
The exact density ratio is
\[
\log\frac{N_T^{\nu+\varepsilon a}}{N_T^\nu}
=-\varepsilon J_a-\tfrac12\varepsilon^2\int_0^Ta_t^2\dd t.
\]
Exponential moments of stochastic integrals with bounded integrands justify differentiating the objective under expectation. Define
\[
R_T=\sum_j r_jc_jz^{-r_j}L_T^{-r_j},\quad
R_t=\E[R_T\mid\cF_t],\quad
\dd R_t=H_t^B\dd B_t+H_t^W\dd W_t.
\]
The first variation is $\E[R_TJ_a]$. Martingale representation, It\^o isometry, and conditional expectation yield
\begin{equation}\label{eq:variationFOC}
0=\E\int_0^Ta_t(H_t^B+\nu_tR_t)\dd t,
\qquad H^B+\nu R=0\quad\dd t\otimes\dd\Pp\text{-a.e.}
\end{equation}
For each exponent $r$, let
\[
S_t^r=\E[e^{\kappa_rA_T}N_T^{-r}\mid\cF_t^B],
\qquad \dd S_t^r=h_t^r\dd B_t.
\]
Conditional Gaussian integration over future traded noise gives
\[
\E[L_T^{-r}\mid\cF_t]=Z_t^{-r}e^{-\kappa_rA_t}S_t^r.
\]
Substituting into~\eqref{eq:variationFOC} yields
\begin{equation}\label{eq:powerindependence}
\sum_j r_jc_jz^{-r_j}Z_t^{-r_j}e^{-\kappa_{r_j}A_t}
(h_t^{r_j}+\nu_tS_t^{r_j})=0.
\end{equation}
For almost every $t>0$, condition on $\cF_t^B$. The parenthesized coefficients are known, while $Z_t^{-1}$ is a nondegenerate lognormal random variable with support $(0,\infty)$, since $A_t\ge\lambda_0^2t$. Distinct real powers are linearly independent on this interval. Indeed, divide a vanishing finite sum by its largest power and let the argument tend to infinity, then proceed by induction. Thus
$h_t^r=-\nu_tS_t^r$ for every exponent.

Uniqueness of the linear stochastic equation gives $S_t^r=S_0^rN_t$. At the terminal time,
\begin{equation}\label{eq:incompatible}
N_T=(S_0^r)^{-1/(r+1)}e^{rA_T/2}.
\end{equation}
Two distinct exponents force $A_T$ to be deterministic.

The function $\lambda^2$ is nonconstant. Choose two small neighborhoods on which its ranges are separated. Construct two continuous factor paths from the same initial state $y$, each reaching one of these neighborhoods in an arbitrarily short initial period and remaining there until the terminal time. Their opportunity clocks differ when the initial period is sufficiently short. Gronwall's inequality makes the solution map of the additive-noise factor equation continuous with respect to the driving path. Each factor path $\gamma$ corresponds to the driving path
$\gamma_t-y-\int_0^t\beta(\gamma_u)\dd u$.
Brownian full support and continuity of the opportunity-clock functional give two disjoint clock intervals with positive probability, contradicting~\eqref{eq:incompatible}.

Proposition~\ref{prop:restricted} supplies a bounded optimizing pair for the restricted problem. If its value equaled the full-information value, its coefficient would also be locally optimal against all full-filtration perturbations at the same multiplier, giving the preceding contradiction. The inequality is therefore strict. Theorem~\ref{thm:regular} supplies attainment of the full dual problem, and the same argument excludes factor predictability of its optimizer.
\end{proof}
The optimal coefficient has the wealth--factor Markov representation~\eqref{eq:nustar}. The theorem shows that the wealth coordinate generally cannot be removed. Inequality~\eqref{eq:information} concerns a restriction on dual information. It does not define or compare the investor's welfare under a different information constraint on the primal portfolio.

\subsection{Purchasing-power preferences and short-horizon hedging demand}\label{sec:purchasing}
Let $U_0$ be a state-independent utility satisfying Assumption~\ref{ass:smooth}, and let $g\in C_b^{6+\alpha}(\R^d)$. Define
\begin{equation}\label{eq:purchasing}
U(x,y)=U_0(xe^{-g(y)}).
\end{equation}
Here $e^{g(Y_T)}$ is the terminal price index relative to the unit in which wealth is measured, with deterministic positive lower and upper bounds. If $h_{00}(\ell)=\log U_0'(e^\ell)$, then
\begin{align}\label{eq:purchasingderivatives}
h_0(\ell,y)&=h_{00}(\ell-g(y))-g(y),\notag\\
p_0&=h_{00}'(\ell-g(y)),\qquad
s_0=(A_{U_0}(e^{\ell-g(y)})-1)\nabla g(y),\notag\\
\widetilde U(z,y)&=\widetilde U_0(ze^{g(y)}).
\end{align}
These identities follow from the chain rule and a change of variables in the definition of the conjugate. Boundedness of $g$ places $e^{-g(y)}$ in a compact subset of the positive axis, and all the required preference conditions follow.

Write
\[
A_0(\ell,y)=A_{U_0}(e^{\ell-g(y)}),\qquad
v_g(y)=C^\top\nabla g(y),\qquad
\mathcal H(\ell,y,\tau)=\frac{C^\top s(\ell,y,\tau)}{-p(\ell,y,\tau)}.
\]
The vector $\mathcal H$ is the factor-hedging component of proportional exposure.
\begin{proposition}[Short-horizon purchasing-power demand]\label{prop:shorthedge}
Fix a finite horizon $T$ on which the smooth nondegenerate estimates hold. There is a constant $A_T<\infty$ such that
\begin{align}\label{eq:shorthedge}
\left|\mathcal H(\ell,y,\tau)
-\left(1-\frac1{A_0(\ell,y)}\right)v_g(y)\right|&\le A_T\tau,\notag\\
\left|\frac{\vartheta^*(e^\ell,y,\tau)}{e^\ell}
-\frac{\lambda(y)}{A_0(\ell,y)}
-\left(1-\frac1{A_0(\ell,y)}\right)v_g(y)\right|&\le A_T\tau,
\end{align}
for all states and $0\le\tau\le T$.
\end{proposition}
\begin{proof}
By~\eqref{eq:hightrace}, $\|h_\tau\|_{C_b^1}$ is bounded on $[0,T]$. Hence
$\|p(\tau)-p_0\|_\infty+\|s(\tau)-s_0\|_\infty\le A_T\tau$.
Both denominators $-p$ and $-p_0$ are at least $a_-$. Substitute~\eqref{eq:purchasingderivatives} into the feedback~\eqref{eq:kappa} and estimate the differences of the quotients to obtain both inequalities.
\end{proof}

Consider the normalized power utilities
\[
u_\gamma(x)=
\begin{cases}(x^{1-\gamma}-1)/(1-\gamma),&\gamma\ne1,\\
\log x,&\gamma=1
\end{cases},
\]
and set $U_0=c_1u_{\gamma_1}+c_2u_{\gamma_2}$, where $c_i>0$ and $0<\gamma_1<1<\gamma_2$. Its relative risk aversion
\[
A_{U_0}(x)=\frac{c_1\gamma_1x^{-\gamma_1}+c_2\gamma_2x^{-\gamma_2}}
{c_1x^{-\gamma_1}+c_2x^{-\gamma_2}}
\]
tends to $\gamma_2>1$ at low wealth and to $\gamma_1<1$ at high wealth. Solving $A_{U_0}(xe^{-g(y)})=1$ gives the terminal wealth threshold
\[
x_0(y)=e^{g(y)}
\left(\frac{c_2(\gamma_2-1)}{c_1(1-\gamma_1)}\right)^{1/(\gamma_2-\gamma_1)}.
\]
At a state with $v_g(y)\ne0$, the terminal hedge has positive projection on $v_g(y)$ below $x_0(y)$, zero projection at $x_0(y)$, and negative projection above it.
\begin{corollary}\label{cor:reversal}
Under these purchasing-power preferences and the smooth nondegenerate market assumptions, fix $y_0$ with $v_g(y_0)\ne0$. Choose compact wealth intervals in $(0,x_0(y_0))$ and $(x_0(y_0),\infty)$, respectively. There are a neighborhood of $y_0$ and a time $\tau_0>0$ such that throughout the neighborhood, for $0\le\tau\le\tau_0$,
\[
\mathcal H(\log x,y,\tau)\cdot v_g(y)>0
\quad\text{on the low-wealth interval},
\]
\[
\mathcal H(\log x,y,\tau)\cdot v_g(y)<0
\quad\text{on the high-wealth interval}.
\]
\end{corollary}
\begin{proof}
At $\tau=0$ the inner product is $(1-A_0^{-1})|v_g|^2$. At $y=y_0$ its absolute value has a positive minimum over the two compact intervals. Continuity preserves half this minimum in a neighborhood of $y_0$. The uniform estimate~\eqref{eq:shorthedge} and boundedness of $v_g$ preserve both signs for sufficiently short horizons.
\end{proof}
This corollary describes a change in the direction of the factor-hedging component. For $U_0(x)=\log x$, one has $s_0=0$ and the price index contributes only an additive utility term. Direct calculation gives
\[
V(x,y,\tau)=\log x+\E_y\left[\tfrac12\int_0^\tau|\lambda(Y_t)|^2\dd t-g(Y_\tau)\right],
\qquad \vartheta^*/x=\lambda,\qquad \nu^*=0.
\]
General power mixtures and bounded logarithmic modulations are developed in Appendix~\ref{app:preferences}.

\section{Attainment under square-integrable strategies}\label{sec:attainment}
\subsection{Proof of the terminal-payoff criterion}
Throughout this subsection, $c$, $U$, $Z$, $z$, and $H$ satisfy the hypotheses of Theorem~\ref{thm:L2}. In particular, $c$ is deterministic and bounded, and the budget and integrability conditions are~\eqref{eq:staticassumptions}. Write
\[
A=\int_0^T c_t^2\dd t
\]
for the accumulated squared market price of risk.
\begin{proof}[Proof of Theorem~\ref{thm:L2}]

For any competing wealth process, $ZX$ is a nonnegative local martingale. The budget inequality and Fenchel's inequality therefore give
\begin{equation}\label{eq:staticupper}
\E U(X_T)\le\E\widetilde U(zZ_T)+zx=\E U(H).
\end{equation}
Concavity bounds the positive part of utility by a linear function, while the square-integrability condition makes $X_T$ integrable. The expectation is consequently well defined in the extended sense.

Let
\[
H_n=\frac{x}{\E[Z_T(H\wedge n)]}(H\wedge n).
\]
The payoff is bounded, strictly positive, and measurable with respect to the traded Brownian motion, because $c$ is deterministic. Under $\dd\Qq=Z_T\dd\Pp$, the process $W_t^\Qq=W_t+\int_0^t c_u\dd u$ is Brownian and remains independent of the additional factor Brownian motion. Hence conditioning $H_n$ on the full filtration is the same as conditioning it on the traded filtration. Martingale representation in that filtration gives a replication with initial wealth $x$ and bounded nonnegative wealth.

We verify square-integrable admissibility under $\Pp$. With $M=\|c\|_\infty$,
\[
|\vartheta|^2+2cX\vartheta\ge\tfrac12|\vartheta|^2-2M^2X^2.
\]
For a localizing sequence $\tau_j\uparrow T$ and $\kappa>2M^2$, the stopped It\^o identity gives
\[
\frac12\E\int_0^{\tau_j}e^{\kappa t}|\vartheta_t|^2\dd t
\le \E[e^{\kappa\tau_j}X_{\tau_j}^2]-X_0^2.
\]
The bounded replication wealth is continuous through $T$. Dominated convergence on the right and monotone convergence on the left prove $\E\int_0^T|\vartheta_t|^2\dd t<\infty$.

The normalization constants decrease to one, so $U(H_n)\ge U(H\wedge n)$. The variable $U(H\wedge1)=\min\{U(H),U(1)\}$ is integrable by~\eqref{eq:staticassumptions}. Applying monotone convergence to $U(H\wedge n)-U(H\wedge1)$ gives $\E U(H\wedge n)\to\E U(H)$. The upper bound~\eqref{eq:staticupper} now implies $\E U(H_n)\to\E U(H)$.

If an admissible portfolio attains the value, its terminal Fenchel gap and budget slack are nonnegative and have zero expected sum. Strict concavity forces $X_T=H$. Every admissible portfolio, however, satisfies
\begin{equation}\label{eq:energyterminal}
\E|X_T|^2\le3x^2+3(1+TM^2)\E\int_0^T|\vartheta_t|^2\dd t<\infty.
\end{equation}
This proves necessity.

Conversely, suppose $H\in L^2(\Pp)$. Replicate the unnormalized payoffs $H\wedge n$, each at its own initial price. For differences of two such replications, the exponential-square It\^o estimate gives
\[
\E\int_0^T|\Delta\vartheta_t|^2\dd t
\le2e^{\kappa T}\E|\Delta H|^2.
\]
The initial-price difference satisfies $|\Delta x|^2\le\E Z_T^2\,\E|\Delta H|^2$. The wealth equation, Cauchy--Schwarz, and the Burkholder--Davis--Gundy inequality then imply
\begin{equation}\label{eq:replicationstability}
\E\sup_{t\le T}|\Delta X_t|^2+
\E\int_0^T|\Delta\vartheta_t|^2\dd t
\le C_T\E|\Delta H|^2.
\end{equation}
The terminal truncations are Cauchy in $L^2(\Pp)$, so the wealth processes and exposures converge in the displayed spaces. Their initial prices converge to $x$. The limiting wealth is nonnegative, has terminal value $H$, and satisfies the original wealth equation and admissibility conditions. This is also a particular instance of a linear $L^2$ backward stochastic equation~\cite{PP90}.

Strict concavity determines the terminal wealth of every optimizer. For any optimal wealth, the nonnegative supermartingale $ZX$ has initial and terminal expectation $x$, and is therefore a martingale closed by $Z_TH$. This determines its wealth path. Uniqueness of the semimartingale decomposition then determines the exposure.
\end{proof}

\subsection{A smooth utility with vanishing relative risk aversion}
Fix $\zeta>0$ and $b_*>1$, and prescribe the inverse marginal utility
\begin{equation}\label{eq:inverseexample}
I_\zeta(z)=z^{-b_*}
\exp\left\{\zeta[\log(1+z^{-1})]^2\right\}.
\end{equation}
Define
\begin{equation}\label{eq:utilityexample}
\widetilde U_\zeta(z)=\int_z^\infty I_\zeta(r)\dd r,
\qquad
U_\zeta(x)=\inf_{z>0}\{\widetilde U_\zeta(z)+xz\}.
\end{equation}
The condition $b_*>1$ makes this integral finite at every $z>0$. The function $I_\zeta$ is smooth, strictly decreasing, and onto $(0,\infty)$. Consequently $U_\zeta$ is a $C^\infty$, strictly increasing, strictly concave utility with the Inada limits and $U_\zeta(0)=0$. Its relative risk aversion is
\begin{equation}\label{eq:exampleaversion}
A_{U_\zeta}(I_\zeta(z))
=\left[b_*+\frac{2\zeta\log(1+z^{-1})}{1+z}\right]^{-1}.
\end{equation}
It varies with wealth and tends to zero as wealth tends to infinity.

For $A>0$, let $N\sim N(0,1)$ and set
\[
Z_A=e^{-\sqrt A\,N-A/2},\qquad H_{z,A}=I_\zeta(zZ_A).
\]
\begin{lemma}[Exact moment boundary]\label{lem:momentboundary}
For every $q>0$ and $z>0$,
\begin{equation}\label{eq:momentboundary}
\E H_{z,A}^q<\infty
\quad\Longleftrightarrow\quad
\begin{cases}
q\zeta A<1/2,\quad\text{or}\\
q\zeta A=1/2\ \text{and}\ \log z>A/2+b_*/(2\zeta)
\end{cases}.
\end{equation}
\end{lemma}
\begin{proof}
Set $u=\sqrt A\,N+c_0$, where $c_0=A/2-\log z$. As $N\to+\infty$,
\[
\log(1+e^u)=u+O(e^{-u}),\qquad
\log I_\zeta(e^{-u})=b_*u+\zeta u^2+o(1).
\]
After multiplication by the standard normal density, the logarithm of the integrand is
\begin{equation}\label{eq:momentexponent}
(q\zeta A-1/2)N^2+
q\sqrt A\{b_*+2\zeta(A/2-\log z)\}N+O(1).
\end{equation}
The $O(1)$ remainder has a finite limit. A negative quadratic coefficient gives integrability, and a positive one gives divergence. When the quadratic coefficient is zero, integrability on the positive half-line holds exactly when the linear coefficient is strictly negative. If that coefficient also vanishes, the integrand tends to a positive constant and its integral diverges. On the negative half-line, $I_\zeta(e^{-u})=e^{b_*u}(1+o(1))$, whose every positive power is integrable. This proves~\eqref{eq:momentboundary}.
\end{proof}

\subsection{The horizon and wealth boundary for attainment}
\begin{theorem}\label{thm:phase}
For utility~\eqref{eq:utilityexample} and deterministic investment opportunities, suppose
\begin{equation}\label{eq:valuevariance}
0<A<\frac1{2\zeta}.
\end{equation}
For every $x>0$, the value in the original admissible class is finite, equals the static conjugate value, and is smooth as a function of $(x,A)$ on this open region. Attainment in~\eqref{eq:admissible} is classified as follows.
\begin{enumerate}
\item If $0<A<1/(4\zeta)$, the optimum is attained at every positive initial wealth.
\item If $A=1/(4\zeta)$, define
\[
z_c=\exp\{A/2+b_*/(2\zeta)\},\qquad
x_c=\E[Z_AI_\zeta(z_cZ_A)].
\]
The optimum is attained exactly when $0<x<x_c$. It is not attained at $x=x_c$ or at any larger wealth.
\item If $1/(4\zeta)<A<1/(2\zeta)$, the supremum is not attained at any positive initial wealth.
\end{enumerate}
In all three cases, the orthogonal dual coefficient $\nu=0$ attains the dual value.
\end{theorem}
\begin{proof}
On every compact subset of~\eqref{eq:valuevariance}, the budget integrand $Z_AI_\zeta(zZ_A)$ and its parameter derivatives admit Gaussian integrable bounds with a strict margin in the quadratic exponent. The conjugate term has the same type of bound. Specifically, for large positive $u$, the substitution $r=e^{-v}$ yields
\[
\widetilde U_\zeta(e^{-u})=\widetilde U_\zeta(1)+
\int_0^u e^{(b_*-1)v+\zeta[\log(1+e^v)]^2}\dd v.
\]
This is bounded by a polynomial in $1+u$ times $e^{\zeta u^2+(b_*-1)u+O(1)}$; for negative $u$ it has order $e^{(b_*-1)u}$. Parameter differentiation of any fixed order introduces only polynomial factors. All required expectations are therefore finite and smooth.

The budget map
\[
x(z,A)=\E[Z_AI_\zeta(zZ_A)]
\]
is strictly decreasing, with strictly negative $z$-derivative $\E[Z_A^2I_\zeta'(zZ_A)]$. Monotone convergence gives the limit infinity as $z\downarrow0$, while dominated convergence gives zero as $z\uparrow\infty$. Every $x>0$ consequently selects a unique smooth multiplier $z(x,A)$. The terminal Fenchel equality makes
$U_\zeta(H)=\widetilde U_\zeta(zZ_A)+zZ_AH$ nonnegative and integrable. Theorem~\ref{thm:L2} applies, and~\eqref{eq:momentboundary} with $q=2$ gives the attainment classification. At the critical point, strict decrease of the budget map makes $z>z_c$ equivalent to $x<x_c$.

Put
\[
v(z,A)=\E\widetilde U_\zeta(zZ_A),\qquad
F_\zeta(x,A)=\inf_{z>0}\{v(z,A)+zx\}.
\]
Differentiating these integrable Gaussian expressions gives
\[
v_A=\tfrac12z^2v_{zz},\qquad v_{zz}>0,\qquad
(F_\zeta)_x=z,\qquad (F_\zeta)_{xx}=-1/v_{zz}<0.
\]
The implicit function theorem therefore gives smoothness of $F_\zeta$ and
\begin{equation}\label{eq:phaseHJB}
(F_\zeta)_A=-\frac{(F_\zeta)_x^2}{2(F_\zeta)_{xx}}.
\end{equation}
At $A=0$, $Z_0=1$ and $F_\zeta(x,0)=U_\zeta(x)$. To check the trace, fix $z$ in a compact subinterval of $(0,\infty)$. For $0\le A\le A_0<1/(2\zeta)$ the same Gaussian tail bound dominates the budget and conjugate integrands uniformly. Thus $x(z,A)\to I_\zeta(z)$ and $v(z,A)\to\widetilde U_\zeta(z)$ locally uniformly in $z$ as $A\downarrow0$. Monotonicity of the budget map then gives $z(x,A)\to U_\zeta'(x)$ and $F_\zeta(x,A)\to U_\zeta(x)$ locally uniformly in $x>0$. For a constant risk price $c$, the function $V(x,\tau)=F_\zeta(x,c^2\tau)$ satisfies the portfolio HJB equation on $0<c^2\tau<1/(2\zeta)$. When $c=0$, holding cash attains $U_\zeta(x)$ for every horizon by concavity.

For dual attainment, let $Z_T$ denote the traded density, which has the same law as $Z_A$, and write $L_T^\nu=Z_TN_T^\nu$. Enlarge the initial $\sigma$-field by the entire traded Brownian path. The independent factor motion $B$ is still Brownian, and $N^\nu=\cE(-\int\nu^\top\dd B)$ is a true martingale there for every bounded full-filtration coefficient $\nu$. Hence $\E[N_T^\nu\mid\cF_T^W]=1$, where $\cF_T^W$ is the traded Brownian $\sigma$-field. Since $Z_T$ is $\cF_T^W$-measurable, conditional Jensen's inequality gives
\[
\E\big[\widetilde U_\zeta(zL_T^\nu)\mid\cF_T^W\big]\ge \widetilde U_\zeta(zZ_T).
\]
The choice $\nu=0$ realizes equality for each multiplier. Taking $z=z(x,A)$ also attains the outer dual value.
\end{proof}

For example, if $b_*=2$, $\zeta=3/8$, and the constant risk price is one, the critical horizon for square-integrable attainment is $T=2/3$, and the value is finite and smooth for $0<T<4/3$. The critical multiplier is $z_c=e^3$. In particular, at $T=1$ every positive initial wealth has a finite classical value, while the supremum is unattained in the original square-integrable strategy class. A nondegenerate Brownian factor with any fixed correlation may be added, with coefficients independent of it. The original asset and factor coefficients can all be smooth and bounded, and both volatilities can be bounded away from zero. This example separates the moment requirement on the optimal payoff from classical regularity of the value.

\section{Conclusion}
The negative log-wealth derivative of log marginal utility is indirect relative risk aversion, and the factor gradient enters the hedging term. Their joint bound controls both the optimal exposure and the orthogonal component of its supporting density. With several assets and smooth state-dependent preferences, a uniform positive lower bound on the risk-price component orthogonal to the factor-hedging span ensures uniform parabolicity. A scalar reaction equation supplies another class of primitive conditions in correlated single-factor markets. For state-independent utility, mollification reduces the assumptions to $C^4$ regularity and positive lower and upper bounds on relative risk aversion. In an orthogonal single-factor market, finite-order zeros of the risk price remain compatible with a classical value and a strong optimal portfolio on the given probability space. Bounded orthogonal coefficients of the optimal density yield exact deterministic dual truncation, uniformly over initial states and multipliers.

With deterministic opportunities the static budget selects a single candidate payoff. Replication in the admissible strategy class is possible exactly when this payoff is square-integrable under the physical probability. For the utility in~\eqref{eq:utilityexample}, even the boundary between attainment and nonattainment lies inside the region of smooth finite values. The HJB equation holds throughout this smooth-value region. The second moment of the static payoff determines where the value is attained.

\appendix
\section{Power mixtures and relative curvature}\label{app:preferences}
\subsection{Two classes of nonhomothetic utility mixtures}
Let $\mu$ be a finite nonzero positive measure supported on $[r_-,r_+]\subset(0,\infty)$. Define
\begin{equation}\label{eq:continuousmixture}
\widetilde U(z)=\int z^{-r}\mu(\dd r),\qquad
U(x)=\inf_{z>0}\{\widetilde U(z)+xz\},\qquad
I(z)=\int r z^{-r-1}\mu(\dd r).
\end{equation}
Compact support permits differentiation under the integral to every order. The inverse marginal $I$ is strictly decreasing and maps $(0,\infty)$ onto itself. The unique minimizer is therefore smooth, with $U'=z$ and $U''=1/I'(z)<0$, and the Inada limits hold. As $z\uparrow\infty$, both $\widetilde U(z)$ and $zI(z)$ tend to zero, so $U(0)=0$.

Terminal relative risk tolerance is
\begin{equation}\label{eq:mixturetolerance}
H_0(q)=\frac{\int r(r+1)e^{-rq}\mu(\dd r)}{\int r e^{-rq}\mu(\dd r)}
\in[1+r_-,1+r_+].
\end{equation}
This is the mean of $r+1$ under the probability measure $r e^{-rq}\mu(\dd r)/\int r e^{-rq}\mu(\dd r)$. Its normalized moments satisfy $m_j'=-m_{j+1}+m_jm_1$. All their derivatives are therefore polynomials in moments of a random variable in a fixed compact interval, and are uniformly bounded. Since $\partial_\ell=-H_0^{-1}\partial_q$, all required logarithmic wealth derivatives of relative risk aversion are bounded. A bound on the next derivative supplies the corresponding H\"older regularity, proving Assumption~\ref{ass:smooth}. If $\mu$ is not concentrated at one point, $H_0'$ is minus the variance of $r$ under the tilted measure and is strictly negative, so relative risk aversion is nonconstant. In each market where the gradient bound of Proposition~\ref{prop:gradientbound} holds, the indirect relative risk tolerance satisfies
\[
1+r_-\le H\le1+r_+.
\]

A second class is defined directly through primal utility. Let $\chi$ be a finite nonzero positive measure supported on $[\gamma_-,\gamma_+]\subset(0,\infty)$, and set
\begin{equation}\label{eq:primalmixture}
U(x)=\int u_\gamma(x)\chi(\dd\gamma),\qquad
u_\gamma(x)=
\begin{cases}(x^{1-\gamma}-1)/(1-\gamma),&\gamma\ne1,\\
\log x,&\gamma=1
\end{cases}.
\end{equation}
The integral representation $u_\gamma(x)=\int_1^x r^{-\gamma}\dd r$ removes the apparent singularity at $\gamma=1$. Consequently,
\[
U'(x)=\int x^{-\gamma}\chi(\dd\gamma),\qquad
A_U(x)=\frac{\int\gamma x^{-\gamma}\chi(\dd\gamma)}{\int x^{-\gamma}\chi(\dd\gamma)}
\in[\gamma_-,\gamma_+].
\]
The same normalized-moment argument applies directly in logarithmic wealth coordinates. Moreover, $U(1)=0$ and $h_0(0)=\log\chi([\gamma_-,\gamma_+])$. All smooth preference conditions hold, and the exponent interval may lie on either side of one or cross one. If the measure is not concentrated at a single point, $\partial_\ell A_U$ is a strictly negative tilted variance, making the utility nonhomothetic. Both constructions describe a single investor's utility and a single common portfolio choice.

A useful two-power conjugate is
\begin{equation}\label{eq:twopower}
\widetilde U(z)=z^{-1}+\tfrac12z^{-2},\qquad
I(z)=z^{-2}+z^{-3},\qquad
A_U(I(z))=\frac{z+1}{2z+3}.
\end{equation}
The same bound specializes to $2\le H\le3$ for this utility.

\subsection{Bounded logarithmic modulation and horizon-uniform curvature}
Take $a,r>0$ and $f\in C_b^{6+\alpha}(\R)$. Suppose that, for some $0<e<1$,
\begin{equation}\label{eq:modconditions}
1-e\le f\le1+e,\qquad
 g=rf-f',\quad\inf g>0,\qquad
\delta_f=\|g'/g\|_\infty<r.
\end{equation}
Define $\widetilde U_f(z)=az^{-r}f(\log z)$ and let $U_f$ be the associated utility obtained by the concave Fenchel transform. Its inverse marginal is
\[
I(z)=az^{-r-1}g(\log z),\qquad
\frac{\dd\log I(e^q)}{\dd q}=-(r+1)+\frac{g'(q)}{g(q)}.
\]
Thus $I'<0$, the range of $I$ is the positive axis, and $H_0=r+1-g'/g$ belongs to $[r+1-\delta_f,r+1+\delta_f]$. The positive lower and upper bounds, composition estimates, and inverse-coordinate formula show that $U_f$ satisfies the smooth preference assumptions, with $U_f(0)=0$. The function $f$ need not be periodic.

\begin{proposition}[Uniform relative curvature]\label{prop:modulation}
Suppose the utilities with conjugates $\widetilde U_f$ and $\widetilde U_0(z)=az^{-r}$ both satisfy the hypotheses of the same classical solvability theorem. Write $\Wcal_f$ and $\Wcal_0$ for their dual values in the log-multiplier coordinate. Then
\begin{gather}\label{eq:modbounds}
(1-e)\Wcal_0\le\Wcal_f\le(1+e)\Wcal_0,\qquad
r+1-\delta_f\le H_f\le r+1+\delta_f,\notag\\
(1-e)\left(1-\frac{\delta_f}{r}\right)
\left(1-\frac{\delta_f}{r+1}\right)
\le\frac{Q_f}{Q_0}\le
(1+e)\left(1+\frac{\delta_f}{r}\right)
\left(1+\frac{\delta_f}{r+1}\right).
\end{gather}
The comparison constants are independent of the investment horizon.
\end{proposition}
\begin{proof}
For the same fixed multiplier and each admissible density, the terminal conjugates satisfy $(1-e)\widetilde U_0\le\widetilde U_f\le(1+e)\widetilde U_0$. Taking expectations and then infima gives the value comparison by the proved dual representation. Preservation of the risk-aversion interval gives the bounds on $H_f$. Homogeneity of the reference problem gives $\Wcal_0(q,y,\tau)=e^{-rq}A(y,\tau)$, so $P_0=r\Wcal_0$ and $Q_0=r(r+1)\Wcal_0$.

For the modulated value, $P_q=(1-H_f)P$, and hence for every $u\ge0$,
\[
P(q)e^{-(r+\delta_f)u}\le P(q+u)\le P(q)e^{-(r-\delta_f)u}.
\]
The value comparison implies $\Wcal_f(q)\to0$ as $q\to\infty$. Therefore $\Wcal_f(q)=\int_0^\infty P(q+u)\dd u$. Integration yields $(r-\delta_f)\Wcal_f\le P\le(r+\delta_f)\Wcal_f$. Using $Q=H_fP$ and dividing by the reference curvature proves the claim.
\end{proof}
For example, if $r=1$, $f(q)=1+\varepsilon\sin q$, and $0<|\varepsilon|\le1/10$, then
\[
g(q)=1+\varepsilon(\sin q-\cos q),\qquad
\delta_f\le\frac{\sqrt2|\varepsilon|}{1-\sqrt2|\varepsilon|}<1.
\]
Each such fixed nonzero amplitude is admissible on every finite horizon in the corresponding global market classes.

\subsection{The power-utility representation for one correlated factor}
If $\widetilde U_0(z)=az^{-r}$, then
\[
U_0(x)=(r+1)a\left(\frac{x}{ar}\right)^{r/(r+1)}.
\]
In the one-asset, one-factor model, let
\begin{equation}\label{eq:powerlinear}
\phi_\tau=\tfrac12\phi_{yy}+(\beta+r\rho\lambda)\phi_y
+\frac{r(1+r\rho^2)}2\lambda^2\phi,
\qquad \phi(y,0)=1.
\end{equation}
The solution $\phi$ is classical on each finite horizon, and its Feynman--Kac representation gives $\phi>0$. The corresponding candidates are
\begin{equation}\label{eq:powerexplicit}
V_0(x,y,\tau)=U_0(x)\phi^{1/(1+r\rho^2)},\qquad
\Wcal_0(q,y,\tau)=ae^{-rq}\phi^{(r+1)/(1+r\rho^2)}.
\end{equation}
Writing $V_0=U_0F$ reduces the HJB equation to
\[
F_\tau=\tfrac12F_{yy}+(\beta+r\rho\lambda)F_y
+\tfrac r2\lambda^2F+\tfrac{r\rho^2}{2}\frac{F_y^2}{F}.
\]
For $F=\phi^\gamma$, the coefficient of the quadratic gradient term is proportional to $\gamma((1+r\rho^2)\gamma-1)$. Thus $\gamma=1/(1+r\rho^2)$ gives~\eqref{eq:powerlinear}. This is the power transformation of Zariphopoulou~\cite{Zar01} in the present parameters. In the market classes covered here, Section~\ref{sec:finance} verifies that $V_0$ is the portfolio value and $\Wcal_0$ its dual.

\section{Exact regularity in deterministic factor regions}\label{app:clock}
\subsection{The opportunity clock for a compact mixture of powers}
Take the conjugate mixture~\eqref{eq:continuousmixture} from Appendix~\ref{app:preferences}, and set $\kappa_r=r(r+1)/2$. For $A\in\R$, define
\begin{equation}\label{eq:clockgeneral}
\mathfrak F_\mu(x,A)=\min_{z>0}
\left\{\int e^{\kappa_rA}z^{-r}\mu(\dd r)+xz\right\}.
\end{equation}
The unique minimizer $z=z(x,A)$ satisfies
\[
x=\int r e^{\kappa_rA}z^{-r-1}\mu(\dd r).
\]
Strict convexity, coercivity at both endpoints, and the implicit function theorem show that $\mathfrak F_\mu$ is smooth on $(0,\infty)\times\R$, with
\begin{equation}\label{eq:clockderivative}
(\mathfrak F_\mu)_A(x,A)=
\int\kappa_r e^{\kappa_rA}z(x,A)^{-r}\mu(\dd r)>0.
\end{equation}
Negative values of $A$ are used only to extend this deterministic function smoothly. Actual opportunity clocks remain nonnegative.

\begin{proposition}[Value at a deterministic opportunity clock]\label{prop:clock}
In a market with bounded deterministic risk price $c_t$, put $A=\int_0^Tc_t^2\dd t$. The value for the conjugate mixture~\eqref{eq:continuousmixture} in the original class~\eqref{eq:admissible} is $\mathfrak F_\mu(x,A)$, and is attained by a strictly positive wealth process. The filtration may contain additional independent Brownian information.
\end{proposition}
\begin{proof}
Set $Z_t=\cE(-\int_0^tc_u\dd W_u)$ and $z=z(x,A)$. Every admissible portfolio satisfies $\E[Z_TX_T]\le x$. The identity $\E Z_T^{-r}=e^{\kappa_rA}$ and Fenchel's inequality make~\eqref{eq:clockgeneral} a common upper bound.

Let $A_t=\int_t^Tc_u^2\dd u$, and define
\[
J_r(t)=r z^{-r-1}e^{\kappa_rA_t}Z_t^{-r-1},\qquad
X_t^*=\int J_r(t)\mu(\dd r),\qquad
\vartheta_t^*=c_t\int(r+1)J_r(t)\mu(\dd r).
\]
It\^o's formula gives
\[
\dd J_r=(r+1)c_tJ_r\dd W_t+(r+1)c_t^2J_r\dd t.
\]
The exponent set is compact and $c$ is bounded, so all required moments are uniform in $r$, permitting interchange of the parameter integral and stochastic integrals. Thus $X^*$ starts from $x$, is strictly positive, and satisfies the wealth equation. It has running moments of every positive order and square-integrable exposure. At the terminal time, $X_T^*=I(zZ_T)$ and $\E[Z_TX_T^*]=x$. The budget and Fenchel equalities prove optimality.
\end{proof}

\subsection{Local equivalence of regularity}
Suppose the factor diffusion vanishes on a neighborhood of the reachable paths under consideration. Its deterministic flow satisfies
\[
\dot\varphi_u(y)=b(\varphi_u(y)),\qquad \varphi_0(y)=y.
\]
Define
\begin{equation}\label{eq:flowclock}
A(y,\tau)=\int_0^\tau\lambda(\varphi_u(y))^2\dd u.
\end{equation}
For each initial state the opportunity set is deterministic. Proposition~\ref{prop:clock} gives
$V(x,y,\tau)=\mathfrak F_\mu(x,A(y,\tau))$.

\begin{theorem}[Transfer of clock regularity]\label{thm:clockregularity}
Fix $x_0>0$. On an open set of factor and positive remaining-time states where the preceding representation holds,
\begin{equation}\label{eq:clockiff}
V(x_0,\cdot,\cdot)\in C^{2,1}_{\mathrm{loc}}
\quad\Longleftrightarrow\quad
A\in C^{2,1}_{\mathrm{loc}}.
\end{equation}
At fixed horizon, the same equivalence holds for $C^j_{\mathrm{loc}}$ and $C^{j,\gamma}_{\mathrm{loc}}$, for every integer $j\ge0$ and $0<\gamma\le1$. If the stated regularity holds at one positive wealth level, it holds at all positive wealth levels.
\end{theorem}
\begin{proof}
Composition with the smooth function $\mathfrak F_\mu$ proves sufficiency. By~\eqref{eq:clockderivative}, for fixed $x_0$ the map $A\mapsto\mathfrak F_\mu(x_0,A)$ has a smooth inverse near every actual clock value, including $A=0$. Hence
\[
A(y,\tau)=\mathfrak F_\mu(x_0,\cdot)^{-1}(V(x_0,y,\tau)),
\]
locally. Smooth composition preserves the stated regularity classes on compact subsets, proving necessity. Wealth derivatives and the required mixed derivatives follow from the chain rule for the smooth outer function.
\end{proof}

\subsection{Every finite order of derivative loss}
\begin{proposition}[A prescribed loss of differentiability]\label{prop:allorders}
For every integer $j\ge1$, there exist globally Lipschitz market and factor coefficients of at most linear growth, a constant strictly positive asset volatility, a smooth bounded strictly positive risk price, and a nonhomothetic $C^\infty$ utility such that the portfolio value is locally $C^{j-1,1}$ but not $C^j$ in the factor at zero. The optimizing portfolios for initial states in this neighborhood satisfy~\eqref{eq:admissible}. The construction applies to every fixed $\rho\in(-1,1)$.
\end{proposition}
\begin{proof}
Take the two-power utility~\eqref{eq:twopower}, and set
\[
b(y)=|y|,\qquad
a_F(y)=\begin{cases}
0,&|y|\le1,\\
\exp[-(y^2-1)^{-2}],&|y|>1
\end{cases}.
\]
At $\pm1$ all derivatives from outside the interval tend to zero, so the flat extension is smooth; its first derivative is globally bounded. Choose $\chi\in C_c^\infty$ equal to one near zero, and put $\lambda(y)=1+\varepsilon\chi(y)y^j$, where $\varepsilon>0$ is small enough that $\lambda\ge1/2$. Take the asset volatility to be a constant $\sigma_0>0$ and the excess drift to be $\sigma_0\lambda$. All coefficients satisfy the stated conditions.

For every fixed finite horizon, a sufficiently small initial $y$ makes the entire factor path remain where $a_F=0$ and $\chi=1$. The unique path is $ye^u$ for $y\ge0$ and $ye^{-u}$ for $y<0$. Both Brownian terms vanish, independently of $\rho$. The two opportunity clocks are exactly
\begin{equation}\label{eq:clockjets}
A_\pm(y,\tau)=\tau+
2\varepsilon y^j\int_0^\tau e^{\pm ju}\dd u
+\varepsilon^2y^{2j}\int_0^\tau e^{\pm2ju}\dd u.
\end{equation}
The derivatives of orders below $j$ agree at zero, while
\[
\partial_y^jA_+(0,\tau)-\partial_y^jA_-(0,\tau)
=2\varepsilon(j-1)!\{e^{j\tau}+e^{-j\tau}-2\}>0.
\]
The representation $V=\mathfrak F_\mu(x,A)$ and~\eqref{eq:clockderivative} give
\begin{equation}\label{eq:valuejump}
\partial_y^jV_+(x,0,\tau)-\partial_y^jV_-(x,0,\tau)
=2\varepsilon(j-1)!\{e^{j\tau}+e^{-j\tau}-2\}
(\mathfrak F_\mu)_A(x,\tau)>0.
\end{equation}
Piecewise smoothness and matching lower-order derivatives give $C^{j-1,1}$ regularity. Proposition~\ref{prop:clock} supplies a strictly positive admissible optimizer for initial states in the neighborhood. Inverse density moments under a bounded risk price also give a finite dual upper bound at every initial factor state. The optimization problem is therefore finite globally.
\end{proof}

If $b=a_F=0$ and $\lambda(y)=\tanh y$, the clock is $A(y,\tau)=\tau\tanh^2y$. By~\eqref{eq:clockiff}, the value for the same utility is smooth at $y=0$, where the optimal risky exposure vanishes.

\section{Time dependence, factor coordinates, and sensitivity}\label{app:extensions}
\subsection{A Banach time topology for nonautonomous coefficients}
For every finite calendar interval $[0,T]$, assume
\begin{equation}\label{eq:timeBanach}
\beta\in C^1([0,T];C_b^{4+\alpha}(\R^d;\R^d)),\qquad
\lambda\in C^1([0,T];C_b^{4+\alpha}(\R^d;\R^n)).
\end{equation}
Time differentiation is taken in the displayed Banach norms. Thus, for $a=\beta,\lambda$,
\[
\sup_{t\le T}(\|a(t)\|_{C_b^{4+\alpha}}+
\|\partial_ta(t)\|_{C_b^{4+\alpha}})<\infty,
\qquad
\|a(t)-a(s)\|_{C_b^{4+\alpha}}\le M_T|t-s|.
\]
Keep $C$ constant and require
\begin{equation}\label{eq:timeseparation}
\inf_{0\le t\le T,\,y}|\Pi\lambda(t,y)|>0.
\end{equation}
The terminal preference satisfies Assumption~\ref{ass:smooth}. Write the value as $V(x,y,t;T)$ and set
$h(\ell,y,\tau)=\log V_x(e^\ell,y,T-\tau;T)$.

\begin{proposition}\label{prop:time}
Under~\eqref{eq:timeBanach}--\eqref{eq:timeseparation}, the smooth-preference conclusions of Theorem~\ref{thm:regular} hold on every fixed interval $[0,T]$. A single deterministic bound on the dual coefficient applies to all initial calendar times, initial states, and multipliers within that interval.
\end{proposition}
\begin{proof}
Replace the autonomous coefficients in~\eqref{eq:nonlinear} by $\beta(T-\tau,y),\lambda(T-\tau,y)$, and denote the resulting map by $\mathcal F_T(\tau,f)$. On a bounded neighborhood where $-p$ and $|k|$ have common positive lower bounds, the H\"older product and composition estimates give
\begin{align*}
&\|\mathcal F_T(\tau,f)-\mathcal F_T(\sigma,f)\|_{E_0^\eta}\\
&\quad+
\|D_f\mathcal F_T(\tau,f)-D_f\mathcal F_T(\sigma,f)\|
_{\mathcal L(E_1^\eta,E_0^\eta)}\le A|\tau-\sigma|.
\end{align*}
The sectorial-domain verification in Lemma~\ref{lem:local} is uniform on this neighborhood. Lunardi's nonautonomous local theorem~\cite[Theorem~8.1.1]{Lun95} therefore applies in the actual Banach norms.

The gradient estimate uses only spatial differentiation, so $K(T)$ is formed from the supremum of the coefficient norms over $[0,T]$. The height barriers hold with $C_0=\sup_{\tau\le T}\|\mathcal F_T(\tau,0)\|_\infty$. The divergence equations give the same parabolic H\"older bounds for $\nabla h$, and~\eqref{eq:timeBanach} makes the market coefficients and their spatial derivatives Lipschitz in time. The three spatial differentiations used in~\eqref{eq:highbounds} therefore give the same fifth-order bound on positive-time strips. Estimate~\eqref{eq:interpolation} gives a strong trace in the original $bc^{4+\eta}$, and joint continuity of $\mathcal F_T$ gives convergence of the time derivative in $bc^{2+\eta}$. The nonautonomous local theorem restarts the solution at this trace. The reconstruction equation and It\^o verification use coefficients at the current calendar time, and the budget and duality arguments remain valid. Norms over the full interval also control every shorter remaining horizon.
\end{proof}

For the scalar comparison equation, calendar-time dependence contributes the source term $-\lambda_t$. All coefficients below are evaluated at $(T-\tau,y)$:
\[
(\partial_\tau-\cL_h)k
=\left(\beta_y-\frac{\lambda_y}\rho\right)k
+\frac{\lambda\lambda_y}\rho-(\beta\lambda)_y
-\frac12\lambda_{yy}-\lambda_t.
\]
When the corresponding conditions on signed sources or deterministic subsolutions and supersolutions hold, the comparison argument of Theorem~\ref{thm:scalar} continues to apply.

\subsection{Nonconstant one-dimensional factor diffusion}
Suppose the physical factor satisfies
\[
\dd Y=b(Y)\dd t+a_F(Y)
\bigl(\rho\dd W+\sqrt{1-\rho^2}\dd B\bigr),
\qquad 0<a_0\le a_F\le a_1<\infty.
\]
Assume $a_F\in C^6(\R)$. The Lamperti transformation
\[
z=\Phi(y)=\int_0^y a_F(v)^{-1}\dd v
\]
is a global increasing $C^7$ diffeomorphism, since $1/a_1\le\Phi'\le1/a_0$. The normalized data are
\begin{equation}\label{eq:lamperti}
\bar\beta=(b/a_F-a_F'/2)\circ\Phi^{-1},\qquad
\bar\lambda=\lambda\circ\Phi^{-1},\qquad
\bar U(x,z)=U(x,\Phi^{-1}(z)).
\end{equation}
It\^o's formula gives unit factor volatility in the normalized coordinate. Whenever~\eqref{eq:lamperti} satisfies the hypotheses of the applicable theorem, the original value is $V(x,y,\tau)=\bar V(x,\Phi(y),\tau)$. Its ordinary classical derivatives follow by the chain rule. The global H\"older bounds and trace are measured in $z$. If $a_F\in C_b^6$, the derivatives of $\Phi$ of orders one through six are bounded, and composition also preserves the little-H\"older trace~\eqref{eq:hightrace} in $y$. A deterministic invertible change of factor coordinates preserves the filtration, the wealth equation, and the expected integral of squared traded exposure. The original-coordinate feedback formulas are
\[
k=\lambda+\rho a_F\partial_y\log V_x,\qquad
\vartheta^*=-xk/p,\qquad
\nu^*=-\sqrt{1-\rho^2}\,a_F\partial_y\log V_x.
\]
The scalar source conditions are differentiated in the normalized coordinate. In the orthogonal finite-order theorem, $\partial_z=a_F\partial_y$, so~\eqref{eq:intrinsicfinite} becomes exactly~\eqref{eq:finitetype}. The corresponding normalized coefficients must satisfy the $C_b^\infty$ assumptions.

\subsection{Initial-state sensitivity in smooth nondegenerate models}
\begin{proposition}[Initial-state derivatives of the dual coefficient]\label{prop:sensitivity}
Fix a finite horizon covered by the smooth nondegenerate results. The optimal orthogonal dual coefficient is continuously differentiable as a function of initial logarithmic wealth and factors, with values in $L^2(\Omega\times[0,T];\R^d)$. The same conclusion holds with the initial logarithmic multiplier in place of initial logarithmic wealth.
\end{proposition}
\begin{proof}
Write $Z_t=(\ell_t^*,Y_t)$. Its drift and diffusion columns from~\eqref{eq:model} and~\eqref{eq:logwealth} are denoted by $b^*$ and $\sigma_j^*$. The smooth nondegenerate estimates give uniform bounds on their first two state derivatives over the fixed horizon. The variational matrix with respect to the initial state $a=(\ell,y)$ satisfies
\[
\dd J_t=Db^*(Z_t,t)J_t\dd t+
\sum_{j=1}^{n+d}D\sigma_j^*(Z_t,t)J_t\dd\mathcal B_t^j,
\qquad J_0=I_{1+d},\quad\mathcal B=(W,B).
\]
The Burkholder--Davis--Gundy and Gronwall inequalities give all required running moments of finite order of $J$. Subtracting the equations for neighboring initial states yields
$\E\sup_t|Z_t^{a+v}-Z_t^a|^r\le A_r|v|^r$.
Expand the coefficients to first order. Their bounded second derivatives bound the remainders by the squared state difference. Substitution into the integral equations shows that the difference quotients converge in $L^2(\Omega;C[0,T])$ to the displayed variational equation. The same estimate for neighboring variational equations gives continuity of the derivative.

Since $\nu_t^*=-D^\top s(Z_t,T-t)$,
\[
D_a\nu_t^*=-D^\top\nabla_{\ell,y}s(Z_t,T-t)J_t
\]
holds in the stated $L^2$ space. For an initial multiplier $e^q$, the initial wealth is determined by $h(\ell,y,T)=q$, with $\ell_q=1/p$ and $\nabla_y\ell=-s/p$. The chain rule proves the second assertion.
\end{proof}

\section*{Symbolic calculations}
The script \path{anc/identities.py} checks the marginal and gradient equations, the density identities, and the algebra behind the opportunity-clock and moment calculations. For the multidimensional identities it uses three traded risks and two factors with symbolic covariance entries. From the source directory, run \texttt{python -m pip install sympy==1.14.0} followed by \texttt{python anc/identities.py}.

\printbibliography
\end{document}